\documentclass[12pt,a4paper]{article}
\usepackage{amsfonts}
\usepackage{curvatureflows}
\newcommand{\CFfigurealt}[1]{\BeginAccSupp{method=escape,Alt={#1}}}
\newcommand{\CFfigureend}{\EndAccSupp{}}
\RequirePackage[unicode]{hyperref}
\newcommand{\CFcontents}{\hypertarget{cfcontents}{}\pdfbookmark[1]{Contents}{cfbookmarkcontents}\tableofcontents}
\newcommand{\CFnotation}{\phantomsection\hypertarget{cfnotation}{}\section*{Index of notation}\addcontentsline{toc}{section}{Index of notation}}
\newcommand{\CFglossary}{\phantomsection\section*{Glossary of key concepts}\addcontentsline{toc}{section}{Glossary of key concepts}}
\newcommand{\sml}{\sffamily\fontsize{10.1}{12.3}\selectfont}
\newcommand{\heading}[1]{\par\begingroup\color{Navy}\fontsize{22.5}{25}\selectfont\bfseries #1\par\endgroup\vspace{2pt}}
\newcommand{\subhead}[1]{\par\addvspace{9pt}{\sffamily\bfseries\color{Navy}\fontsize{13.5}{16.4}\selectfont #1\par}\vspace{-3pt}}
\newcommand{\tagline}[1]{{\sffamily\bfseries\fontsize{10.6}{13}\selectfont\color{Blue}#1\par}}
\newcommand{\CFsubtitle}[1]{{\sffamily\fontsize{13.4}{15.2}\selectfont\color{Blue}#1\par}}
\newcommand{\CFstatus}[1]{\par{\sml\color{Navy}Independent human review is pending.\qquad
\hyperref[#1]{Contributions and AI use\enspace p.\,\pageref*{#1}}\par}}
\newcommand{\CFtag}[1]{{\sffamily\bfseries\color{Navy}#1}}
\newcommand{\CFhyp}[1]{#1\par\nobreak}
\newcommand{\CFdata}[1]{#1\par\nobreak}
\newcommand{\CFcon}{\ignorespaces}
\newcommand{\CFuse}[2]{\hyperref[#1]{#2\,{\sml(p.\,\pageref*{#1})}}}
\newcommand{\CFproofhead}[2]{\par\addvspace{7pt}\Needspace{4\baselineskip}\CFtag{\hyperref[#1]{Proof of #2}}\par\nobreak}
\newcommand{\CFstep}[2]{\par\addvspace{6pt}\Needspace{3\baselineskip}{\sffamily\bfseries\color{Blue}Step #1\enspace ·\enspace\color{Navy}#2}\par\nobreak\vspace{-1pt}\ignorespaces}
\DeclareRobustCommand{\CFprog}[1]{\hyperref[cfprog:#1]{\mbox{[Prog~#1]}}}
\newcommand{\CFprogram}[5]{\par\addvspace{8pt}\Needspace{7\baselineskip}\phantomsection\label{cfprog:#1}%
\noindent\CFtag{[Prog #1]}\quad\texttt{anc/#2}\hfill\CFtag{#3}\par\nobreak
#4\par\nobreak\vspace{-2pt}{\sml #5\par}}
\newcommand{\CFresume}[2]{\par\addvspace{5pt}\Needspace{3\baselineskip}\CFtag{\hyperref[#1]{#2}}\par\nobreak}
\usepackage{mathtools,booktabs,caption,enumitem,tabularx,needspace,titlesec,bookmark}
\input{glyphtounicode}
\CFmeta{1}{An MPF criterion}{30 December 2026 · v4.4}
\hypersetup{pdftitle={From maximum-principle functions to round convergence},
pdfsubject={A criterion for contracting and expanding strictly convex surfaces in \unichar{"211D}\unichar{"00B3}},
pdfkeywords={maximum-principle function, curvature flow, pinching, round convergence, 53E10, 35K55},
pdfauthor={Martin Franzen},bookmarksnumbered=true,bookmarksdepth=2,bookmarksopenlevel=1,
pdfpagelayout=TwoPageRight,linktoc=all}
\colorlet{slate}{Navy!90!Ink}
\titleformat{\section}{\raggedright\color{Navy}\bfseries\fontsize{17.4}{20.4}\selectfont}{\thesection}{.68em}{}
\titleformat{\subsection}{\color{Navy}\sffamily\bfseries\fontsize{13.5}{16.4}\selectfont}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{4pt}{7pt}
\titlespacing*{\subsection}{0pt}{9pt}{4pt}
\newcommand{\lead}[1]{\par\addvspace{7pt}\Needspace{3\baselineskip}{\sffamily\bfseries\color{Navy}#1\par}\nobreak\vspace{-2pt}\ignorespaces}
\newcommand{\deck}[1]{{\sffamily\color{Navy}#1\par}\nobreak}
\newcommand{\jump}[2]{\hyperref[#1]{#2\enspace p.\,\pageref*{#1}}}
\newcommand{\trail}[1]{\par\addvspace{8pt}{\sml\color{Navy}\textbf{#1}\par}}
\newcommand{\back}[2]{\trail{\jump{#1}{Return to #2\enspace\textperiodcentered}}}
\newcommand{\scopebox}[2]{\begin{tcolorbox}[colback=Note,colframe=Navy,leftrule=1pt]\textbf{#1.} #2\end{tcolorbox}}
\newcommand{\figstep}[1]{\refstepcounter{figure}\label{#1}}
\newcommand{\done}{\unskip\nobreak\hfill\(\square\)\par}
\newcommand{\etarat}{\eta_{\mathrm r}}
\newcommand{\R}{\mathbb R}
\newcommand{\Sp}{\mathbb S^2}
\newcommand{\dd}{\mathrm d}
\newcommand{\gb}{\bar g}
\newcommand{\nb}{\bar\nabla}
\newcommand{\Lb}{\bar\Delta}
\newcommand{\rr}{\mathfrak r}
\newcommand{\Ee}{\mathcal E}
\newcommand{\Gg}{\mathcal G}
\newcommand{\LL}{\mathcal L}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\e}{\mathrm e}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\osc}{osc}
\newenvironment{mpffigure}{\par\addvspace{11pt}\noindent\begin{minipage}{\linewidth}\centering}{\end{minipage}\par\addvspace{10pt}}

\tikzset{mpf/.style={>=Stealth,font=\small,text=Ink,line cap=round,line join=round},
  maincurve/.style={draw=Blue,line width=1.35pt},
  contrast/.style={draw=Navy,line width=1.35pt,dash pattern=on 4.5pt off 2.4pt},
  guide/.style={draw=slate!82,densely dotted,line width=.7pt},
  axis/.style={draw=slate,line width=.48pt,->},
  aux/.style={draw=slate!82,line width=.6pt},
  ink/.style={text=Blue}, tag/.style={font=\footnotesize\sffamily\bfseries,text=slate}}

\newcommand{\wrat}{\ensuremath{w_{\mathrm{rat}}}}
\newcommand{\Ur}{\ensuremath{U_{\mathrm{rat}}}}
\newcommand{\fx}[1]{\hyperref[#1]{Figure~\ref*{#1}}}

\begin{document}
\anchorpage{start}{Results at a glance}{The criterion and the two cases}
\CFstrap
{\color{Navy}\fontsize{20.5}{22.7}\selectfont\bfseries\raggedright
From maximum-principle functions\\
to round convergence\par}
\CFsubtitle{A criterion for contracting and expanding strictly convex surfaces in \(\mathbb R^3\)}
{\sffamily\bfseries Martin Franzen\quad\mdseries Aalen University\hfill{\sml\href{mailto:martin.franzen@hs-aalen.de}{martin.franzen@hs-aalen.de}}\par}
\vspace{1pt}
{\fontsize{11.05}{13.6}\selectfont
\textbf{Abstract.} For smooth symmetric speeds of nonzero homogeneity with positive curvature derivatives, a maximum-principle function (MPF) forces smooth closed connected strictly convex surfaces in \(\mathbb R^3\) to converge smoothly to a sphere after centering and rescaling. Four MPF conditions suffice. The earlier asymptotic condition is unnecessary. In contraction the reaction inequality forces a scale-invariant quotient to grow with the curvature ratio. In expansion the quotient can stay bounded. Subtracting the limiting value of its reciprocal gives a new test preserving both gradient inequalities. A twice continuously differentiable speed shows why smooth existence needs separate attention.\par}

\begin{mainresult}{MPF \(\Longrightarrow\) smooth round convergence \enspace · \enspace \hyperref[thm]{Theorem~\ref*{thm}}}
Let a smooth closed connected strictly convex surface in \(\mathbb R^3\) evolve by \(\partial_t X=-F(a,b)\nu\), with outer normal \(\nu\) and principal curvatures \(0<a\leq b\). Suppose \(F\) is smooth and symmetric on the positive quadrant, homogeneous of degree \(\sigma\ne0\), with \(F_a,F_b>0\). If \(F\) admits an MPF as in Definition~\ref{mpf}, then in normal coordinates
\[
  \color{Navy}\frac{M_t-o}{R(t)}\ \longrightarrow\ \mathbb{S}^2
  \quad\text{in }C^\infty\quad\text{as }t\uparrow T .
\]
Here \(T\) is the maximal time and \(R(t)\) the scale in Theorem~\ref{thm}. Center at the extinction point \(x_*\) in contraction and at any fixed point \(o\) in expansion.
\end{mainresult}
{\sffamily\bfseries\color{Navy}Two ways to control the curvature ratio\par}
\vspace{2pt}
\figstep{route}\noindent\CFfigurealt{For a maximum-principle function w, the quotient U is bounded along the flow. In contraction U diverges at large curvature ratios. In expansion a modified quotient does so. Each case bounds b divided by a.}%
\begin{tikzpicture}[x=1mm,y=1mm,every node/.style={inner sep=.5pt,font=\sffamily\fontsize{10.5}{12.2}\selectfont,text=Navy,align=center},
arrow/.style={-{Stealth[length=2.1mm]},draw=Navy,line width=.9pt},
flow/.style={fill=Result,draw=Navy,line width=.65pt,minimum width=69mm,minimum height=14mm}]
\path[use as bounding box] (0,0) rectangle(151,47);
\node at (75.5,44){\bfseries MPF \(w\) of degree \(\chi\)\quad \(\displaystyle U=w^{\sigma/\chi}/|F|\) \quad bounded along the flow};
\draw[arrow] (75.5,39.6) --(75.5,37.5)--(36.5,37.5)--(36.5,33.6);
\draw[arrow] (75.5,39.6)--(75.5,37.5)--(114.5,37.5)--(114.5,33.6);
\node[flow] at (36.5,26.3) {\textbf{Contraction} \(\sigma>0\) \enspace \(o=x_*,\ R\to0\)\\ The reaction inequality gives\\ \(U\to\infty\) as \(b/a\to\infty\).};
\node[flow] at (114.5,26.3) {\textbf{Expansion} \(\sigma<0\) \enspace \(o\) fixed, \(R\to\infty\)\\ A modified test ensures\\ \(\widehat U\to\infty\) as \(b/a\to\infty\).};
\draw[arrow] (36.5,19.1)--(36.5,15.6)--(75.5,15.6)--(75.5,11.3);
\draw[Navy,line width=.9pt] (114.5,19.1)--(114.5,15.6)--(75.5,15.6);
\filldraw[fill=Gold,draw=Navy,line width=.8pt] (75.5,15.6)circle(1.05mm);
\node[draw=Navy,fill=Note,minimum height=9.6mm,minimum width=96mm] at (75.5,6.1){\bfseries Uniform bound on \(b/a\) along the evolving surface};
\end{tikzpicture}\CFfigureend\par
\vspace{-4pt}
{\sml\textbf{Figure \thefigure.} Both branches give pinching. Theorem~\ref{thm} also needs geometric estimates to obtain a smooth limit. Figure~\ref{fig} shows why expansion can require a new test.\par}
\begin{tcolorbox}[colback=Note,colframe=Navy,leftrule=1pt]
{\fontsize{11.3}{13.7}\selectfont\textbf{Scope.} The criterion is sufficient. The converse fails even for mean curvature flow. A \(C^2\) speed can prevent smooth short-time existence (\S\,\ref{obstruction}).\par}
\end{tcolorbox}
\vfill
{\sml\bfseries\color{Navy}\jump{feature}{Result and scales}\hfill\jump{thm}{Theorem A}\hfill\jump{normal}{Proof}\hfill\jump{contract}{Contraction}\hfill\jump{expand}{Expansion}\par}
\CFstatus{credits}
\clearpage
\anchorpage{feature}{Main results\enspace / \enspace The two signs}{The MPF implication and the spherical scales}
\phantomsection\label{feature}
\heading{An MPF forces a round limit}
Let \(\nu\) be the outer normal to a smooth closed connected strictly convex surface in \(\mathbb R^3\). In \(\partial_t X=-F(a,b)\nu\) the principal curvatures satisfy \(0<a\le b\). Take a smooth symmetric speed of degree \(\sigma\ne0\) with \(F_a,F_b>0\). Write \(c=|F(1,1)|\) and \(T\) for the maximal time.
\begin{mainresult}{The implication\hfill\jump{thm}{Theorem A}}
Suppose \(F\) admits a maximum-principle function \(w\). Then the solution stays smooth and strictly convex until \(T\), and in outer normal coordinates
\[
  \color{Navy}\frac{M_t-o}{R(t)}\ \longrightarrow\ \mathbb S^2
  \qquad\text{in }C^\infty\quad(t\uparrow T).
\]
Here \(M_t\) is the surface at time \(t\), and \(o\) is the extinction point in contraction and any fixed point in expansion. The radius \(R\) solves the same equation as a sphere.
\end{mainresult}
\subhead{Which radius gives the unit sphere?}
On a sphere \(a=b=1/R\). Homogeneity gives \(R'=-F(1,1)R^{-\sigma}\). For example, in contraction \((R^{1+\sigma})'=-(1+\sigma)c\). Integrate back from \(R(T)=0\) to obtain the first row.
\begin{center}\small\renewcommand{\arraystretch}{1.48}
\begin{tabular*}{.99\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
\textbf{Motion} & \textbf{Spherical scale \(R(t)\)} & \textbf{Time}\\\midrule
Contraction, \(\sigma>1\) & \(\big[(1+\sigma)c(T-t)\big]^{1/(1+\sigma)}\) & \(T<\infty\)\\
Expansion, \(\sigma=-p\) & &\\[-3pt]
\quad \(0<p<1\) & \(\big[1+(1-p)ct\big]^{1/(1-p)}\) & \(T=\infty\)\\
\quad \(p=1\) & \(R_*e^{ct}\) & \(T=\infty\)\\
\quad \(p>1\) & \(\big[(p-1)c(T-t)\big]^{-1/(p-1)}\) & \(T<\infty\)\\\bottomrule
\end{tabular*}
\end{center}
For \(p=1\) the solution fixes \(R_*>0\). An MPF rules out \(0<\sigma\le1\).
\begin{tcolorbox}[colback=Def,colframe=Navy,leftrule=1pt]
\textbf{Recognizing an MPF.} The symmetric \(C^2\) test \(w\) has degree \(\chi\) with \(\sigma\chi>0\). It vanishes on \(a=b\), is positive elsewhere and has \(w_a<0<w_b\) for \(a<b\). At a maximum its reaction and both gradient coefficients must be nonpositive. \jump{mpf}{The three formulas}
\end{tcolorbox}
\subhead{Reading the limit}
Take \(F=H^2\) with \(H=a+b\). Here \(\sigma=2\) and \(c=4\), so the first row gives \(R(t)=[12(T-t)]^{1/3}\). Once the MPF conditions are verified, the same radius works for every strictly convex initial surface, including an ellipsoid.
\vfill\trail{\jump{overview}{Overview}\hfill\jump{endc}{Contraction}\hfill\jump{ende}{Expansion}}

\clearpage
\CFwhere{Contents\enspace / \enspace Reading guide}
\begingroup\setlength{\parskip}{0pt}
\makeatletter
\renewcommand{\l@section}[2]{\par\addvspace{4pt}\begingroup\color{Navy}\@dottedtocline{1}{0pt}{2em}{#1}{\textbf{#2}}\endgroup}
\makeatother
\CFcontents
\endgroup

\subhead{Following the proof of Theorem A}
The estimates for the test and the speed are common to both directions. Each branch then establishes its own curvature bounds before using the same regularity lemma.
\begin{tcolorbox}[colback=Def,colframe=Navy,leftrule=1pt]
\sml\renewcommand{\arraystretch}{1.36}
\begin{tabularx}{\linewidth}{@{}lXr@{}}
\textbf{Start} & \jump{thm}{Full statement} & \jump{ideas}{Quotients}\\
\textbf{Both signs} & \jump{normal}{Support equation} & \jump{reg}{Regularity}\\
\textbf{Contraction} & \jump{startc}{First pinching estimate} & \jump{endc}{Smooth limit}\\
\textbf{Expansion} & \jump{subtract}{Strict gap} & \jump{ende}{Smooth limit}\\
\textbf{Scope} & \jump{three}{Three tests for one speed} & \jump{obstruction}{Obstruction}
\end{tabularx}
\end{tcolorbox}
\vfill
{\sml\textbf{MSC 2020}\enspace 53E10, 35K55\par
\par}
\clearpage
\anchorpage{left}{Overview\enspace / \enspace 1 of 2}{The question and what was known}\phantomsection\label{overview}
\CFessay\tagline{OVERVIEW \quad 1 / 2}
\heading{When does a bound detect shape?}
Stretch a sphere along one axis into a long ellipsoid of revolution. At the tip, both principal curvatures are equal. Halfway along its length, one curvature is much smaller than the other. To tell whether the surface is becoming round as it moves, we have to detect this discrepancy wherever it occurs, even as the whole surface changes size.

\subhead{What a test can see}
Let the surface expand with speed \(V=(1/a+1/b)^2\), where \(a\le b\) are the principal curvatures. Their reciprocals are the radii of curvature. A natural way to measure the discrepancy is to square the difference of these radii. The resulting function \(w=(1/a-1/b)^2\) vanishes where the curvatures agree and is positive wherever the two curvatures differ.

This choice is an example of a maximum-principle function, or MPF. The idea behind such tests is to look at the point where the discrepancy is greatest. There the evolution equation and the signs of three coefficients prevent the maximum from increasing. The test must vanish precisely at equal curvatures. Its degree of homogeneity must have the same sign as that of the speed. At unequal curvatures it must increase when the larger curvature rises or the smaller one falls. Schn\"urer used this method for individual speeds \cite{Sn1,Sn2}. A question in my dissertation \cite[\S1.4.2]{Diss} was whether the mere existence of a suitable test guarantees a round limit.

\subhead{Where the estimate loses information}
The minimum speed never drops below its positive initial value. Combining these two bounds gives an upper bound on a quantity independent of the size of the ellipsoid,
\[
 U=\frac wV=\left(\frac{b-a}{b+a}\right)^2.
\]
A bound of two allows every ratio. For instance, \(b/a=3\) gives \(U=1/4\), and even as \(b/a\to\infty\) the quotient stays below one. The test passes every sign check, but this estimate loses all control of the shape.

For this particular speed, Gerhardt's theorem already gives convergence \cite{Ge}. Its base \(ab/(a+b)\) is concave. We want an argument that still works when concavity fails. The obstruction is precise. We need to turn an upper bound that allows every ratio into one that excludes large ratios, while keeping the signs that made the maximum principle work.
\vfill\trail{\jump{overviewright}{The change of test}\hfill\jump{firstbases}{The example in full}}
\clearpage
\anchorpage{right}{Overview\enspace / \enspace 2 of 2}{What changes and why it works}\phantomsection\label{overviewright}
\CFessay\tagline{OVERVIEW \quad 2 / 2}
\heading{Subtract the limiting value}
The quotient in our example approaches one from below. Its reciprocal therefore approaches one from above. Subtract one from the reciprocal, then invert again. At every point with unequal curvatures the result is
\[
 \widehat U=\frac{1}{1/U-1}=\frac{(b-a)^2}{4ab}.
\]
Now a bound of two has a geometric consequence. Writing \(r=b/a\ge1\), we have \((r-1)^2\le8r\), hence \(r\le5+2\sqrt6\). Figure~\ref{fig} compares the quotients.

\subhead{Why the new bound is legitimate}
The old estimate alone cannot bound the new quotient. We need a new test and its own initial maximum. In general we subtract the limiting value of \(1/U\), which may also be zero. The first gradient inequality gives a strict bound on the new logarithmic slope. That bound allows us to check both gradient inequalities again. The maximum principle then supplies the missing estimate.

This argument matters for inverse powers above one. For powers up to one, Li, Wang and Wei already obtained round convergence without an MPF \cite{LW1}. For power two, we modify the harmonic base near equal curvatures. Both concavity assumptions fail, yet the proof covers even very long ellipsoids. Three tests for this same family separate the four conditions used here from the extra asymptotic requirement in my dissertation (Table~\ref{three}).

\subhead{From a curvature ratio to a sphere}
In contraction the reaction term already forces the original quotient to grow. Integrating the difference of the principal radii places the shrinking body between nearly equal spheres. Comparing their extinction times locates the center. In expansion, reflection bounds the variation in the support function as the body grows. In both cases the rescaled speed stays between positive constants, so an interior estimate upgrades uniform convergence to smooth convergence.

The two assumptions do different jobs. Mean curvature flow illustrates that a round limit can occur without an MPF \cite{Hu,ASurf}. The example in \hyperref[obstruction]{§\ref*{obstruction}} explains the smoothness assumption by tracking a jump in the third derivative of the speed.
\vfill\trail{\jump{thm}{Theorem A}\hfill\jump{mpf}{The four conditions}\hfill\jump{normal}{Proof}}

\clearpage\CFnormal\setlength{\parskip}{4.2pt plus .6pt minus .4pt}
\setlength{\parskip}{4pt plus .6pt minus .4pt}
\clearpage
\CFwhere{1.1\enspace / \enspace Theorem A}
\section{The round convergence criterion}\label{intro}
\subsection{The flow and its spherical limits}
Does a maximum-principle function force round convergence? We answer this question from the author's dissertation \cite[\S1.4.2, p.~xii]{Diss} for smooth speeds.

\noindent Let $M_0=\partial\Omega_0\subset\R^3$ be the smooth boundary of a compact convex body with positive principal curvatures $a\le b$. Write \(M_t=\partial\Omega_t\) for the evolving boundary and \(X\) for its embedding. With $\nu$ the outer unit normal, consider
\begin{equation}\label{flow}
 \partial_t X=-F(a,b)\nu .
\end{equation}
Assume that $F\in C^\infty((0,\infty)^2)$ is symmetric, homogeneous of degree $\sigma\ne0$, and $F_a,F_b>0$. Thus $\sigma F=aF_a+bF_b>0$. Write $c=\abs{F(1,1)}$, \(H=a+b\) and \(K=ab\).

\begin{CFmain}{\hyperref[cf:guide:thm]{Round convergence for both signs of the speed}}\label{thm}\label{cf:item:1}
\CFhyp{Let $M_0\subset\R^3$ bound a smooth compact convex body with positive principal curvatures $a\le b$. Let the inward speed $F$ on $(0,\infty)^2$ be smooth, symmetric and homogeneous of degree $\sigma\ne0$, with $F_a,F_b>0$. Put $c=|F(1,1)|$ and write $\Sp$ for the unit sphere.

Assume $F$ admits a maximum-principle function (MPF). This is a symmetric $C^2$ test $w$ on $(0,\infty)^2$ of homogeneity degree $\chi$ with $\sigma\chi>0$, zero on the diagonal and positive elsewhere. For $a<b$ require $w_a<0<w_b$ and nonpositive reaction and gradient coefficients $C_w,E_w,G_w$ as in \CFuse{mpf}{Definition~\ref*{mpf}}.}
\CFcon The maximal smooth strictly convex solution $M_t$ of $\partial_t X=-F\nu$ ($\nu$ outer normal, $X$ the embedding) on $[0,T)$ is unique for fixed initial parametrization and has the following behavior.
\par\smallskip\noindent
\textbf{(a) Contraction.} If $\sigma>0$, then $\sigma>1$. The bodies shrink to a point $x_*$ in finite time, with
\[
  \frac{M_t-x_*}{R(t)}\longrightarrow\Sp,\qquad
  R(t)=\big[(1+\sigma)c(T-t)\big]^{1/(1+\sigma)} .
\]
\noindent\textbf{(b) Expansion.} If $\sigma=-p<0$, the bodies exhaust $\R^3$. For every fixed $o\in\R^3$,
\[
 \frac{M_t-o}{R(t)}\longrightarrow\Sp .
\]
The scale and maximal time are given by
\[
 R(t)=\begin{cases}
 [1+(1-p)ct]^{1/(1-p)} & 0<p<1,\quad T=\infty,\\
 R_*\e^{ct} & p=1,\quad T=\infty,\\
 [(p-1)c(T-t)]^{-1/(p-1)}&p>1,\quad T<\infty .
 \end{cases}
\]
Here $R_*>0$ depends on the solution. Both limits hold in $C^\infty$ as $t\uparrow T$, with each surface parametrized by its outer normal.
\end{CFmain}
Euler's identity fixes the direction. Each scale solves the spherical equation \eqref{ode}.
\vfill\trail{\jump{normal}{Proof begins}\hfill\jump{endc}{End of (a)}\hfill\jump{ende}{End of (b)}}

\clearpage
\CFwhere{1.2\enspace / \enspace The four conditions}
\subsection{The maximum-principle criterion}\label{def}

At a positive spatial maximum of $w$, its evolution contains a reaction term and two independent gradient terms. We require each to be nonpositive.

\begin{CFdefinition}{Maximum-principle function for the speed \(F\)}\label{mpf}\label{cf:item:2}
\CFdata{Here $a,b>0$ are the principal curvatures. The smooth symmetric signed speed $F$ has $F_a,F_b>0$ and degree $\sigma\ne0$, i.e., $F(ta,tb)=t^\sigma F(a,b)$ for $t>0$. Subscripts denote partial derivatives. $C_w$ is the reaction coefficient and $E_w,G_w$ are the two gradient coefficients in \eqref{coeff}. The test degree is $\chi$.}
Let $w\in C^2((0,\infty)^2)$ be symmetric and homogeneous of degree $\chi\ne0$. We call $w$ a \emph{maximum-principle function} (MPF) for $F$ if
\begin{enumerate}[label=\textup{(M\arabic*)},leftmargin=3.1em,itemsep=2pt,topsep=2pt,parsep=0pt]
\item $w(a,a)=0$ and $w(a,b)>0$ when $a\ne b$,
\item $\sigma\chi>0$,
\item $w_a<0<w_b$ when $a<b$,
\item $C_w\le0$, $E_w\le0$ and $G_w\le0$ when $a<b$.
\end{enumerate}
\par\CFtag{The coefficients at a maximum.}
\phantomsection\label{def:hessian}For $0<a<b$ and $f=F$ or $w$, set
\[
 \alpha=-\frac{w_a}{w_b},\qquad
 D_\alpha^2 f=f_{aa}+2\alpha f_{ab}+\alpha^2f_{bb},\qquad
 B_\times=\frac{w_b F_a-w_a F_b}{a-b}.
\]
Thus $D_\alpha^2 f$ is the Hessian evaluated twice on $(1,\alpha)$, with $\alpha$ held fixed. The three expressions in (M4) are
\begin{equation}\label{coeff}
\begin{aligned}
 C_w&=\chi w(a^2 F_a+b^2 F_b)+(1-\sigma)F(a^2 w_a+b^2 w_b),\\
 E_w&=w_aD_\alpha^2 F-F_aD_\alpha^2 w+2\alpha^2 B_\times,\\
 \alpha^2G_w&=w_bD_\alpha^2 F-F_bD_\alpha^2 w+2B_\times .
\end{aligned}
\end{equation}
\end{CFdefinition}
Symmetry handles the opposite ordering. At an umbilic the test vanishes, so the quotients in \eqref{coeff} need no interpretation there.

\lead{How this definition differs from the earlier one}
Schn\"urer's search for rational tests \cite[\S4.1]{Sn1}, \cite[\S8.1]{Sn2} led to the criteria in \cite[Definition~1.1]{FK}. The later definition \cite[Definition~4.2]{Fr}, \cite[Definition~8.2]{Diss} also prescribes the asymptotics of $\alpha$ and $\partial_a\alpha$ as $a/b\downarrow0$. Section~\ref{rational} shows how removing this fifth condition affects the choice of test for a fixed speed.

Definition~7.2 of \cite{Diss} allows $F\in C^2$. The algebra of Section~\ref{def} still applies in that class. Theorem~\ref{thm} uses smooth $F$ because smooth existence can fail for a $C^2$ speed (Section~\ref{obstruction}).

The converse fails even for mean curvature flow \cite{Hu}. Every degree-one contracting speed here gives round points \cite[Theorem~1]{ASurf}, while none admits such a test. Section~\ref{context} compares the other cases.

\vfill\trail{\jump{tangent}{Geometry of the level slope}\hfill\jump{oldbranch}{The earlier slope condition}}

\clearpage
\CFwhere{1.3\enspace / \enspace One quotient, two cases}
\subsection{How the proof runs}\label{ideas}

Sections~\ref{normal} and~\ref{evol} give, on the maximal interval,
\begin{equation}\label{bounds}
 0\le w\le w_0:=\max_{M_0}w,\qquad
 \abs F\ge m_0:=\min_{M_0}\abs F>0.
\end{equation}
A bound on $w$ alone need not control $b/a$. Put $r=a/b$ and $x=\log(b/a)$. Then
\begin{equation}\label{U}
 U(x)=\frac{w^{\sigma/\chi}}{\abs F}\le\frac{w_0^{\sigma/\chi}}{m_0}.
\end{equation}
Homogeneity makes $U$ a function of $x$ alone. If $U(x)\to\infty$, this bounds the curvature ratio.

\lead{Contraction}
For $\sigma>0$, the reaction inequality gives
\[
  \frac{\dd}{\dd x}\log\frac{U(x)}{\e^x-1}>0.
\]
Thus $U$ grows at least linearly in $b/a-1$ once $b/a\ge2$. Also, $w=b^\chi w(a/b,1)$ forces $b/a\to1$ wherever $b\to\infty$. Integrating the resulting estimate for the difference of the principal radii gives a spherical approximation at the extinction scale. Section~\ref{contract} controls its center and proves smooth convergence.

\lead{Expansion}
For $\sigma=-p<0$ and $\chi=-d<0$, let $V=-F$. Now $U=w^{p/d}/V$ increases strictly but can have a finite limit. Put $\lambda=\lim_{x\to\infty}1/U(x)$. We replace $w$ by
\begin{equation}\label{change}
  \widehat w=w(1-\lambda U)^{-d/p},\qquad
  \frac{1}{\widehat U}=\frac{1}{U}-\lambda\quad(x>0).
\end{equation}
Section~\ref{subtract} proves a strict inequality for the logarithmic derivative of $1/U$. It ensures that the new test retains both gradient inequalities. As $\widehat U(x)\to\infty$, the bound $\widehat U\le(\max_{M_0}\widehat w)^{p/d}/m_0$ forces $x$ to stay bounded even when \eqref{U} gives no restriction.

To see the difference, compare the curves in \fx{fig} at height two.
\begin{mpffigure}
\CFfigurealt{The original quotient remains below one. The modified quotient crosses two at x approximately 2.292.}%
\begin{tikzpicture}[x=2.25cm,y=1.02cm,>=Stealth,font=\small]
\draw[black!14] (0,2)--(5,2) (0,3)--(5,3);
\draw[slate,densely dotted,thick] (0,1)--(5,1);
\draw[slate,densely dashed,thin] (0,2)--(2.29243,2)--(2.29243,0);
\node[anchor=south west,text=slate] at (.03,2.01) {\footnotesize $\widehat U=2$};
\draw[slate,->] (0,0)--(5.32,0) node[below right=-1pt] {$x$};
\draw[slate,->] (0,0)--(0,3.54);
\foreach \x in {1,2,3,4,5}{\draw[slate] (\x,.05)--(\x,-.05)node[below=1pt]{\x};}
\foreach \y in {1,2,3}{\draw[slate] (.03,\y)--(-.03,\y)node[left=1pt]{\y};}
\node[below left=1pt] at (0,0){0};
\draw[Navy,line width=1.55pt,dash pattern=on 5pt off 2pt]
 plot[domain=0:5,samples=110] (\x,{((exp(\x)-1)/(exp(\x)+1))^2});
\draw[Blue,line width=1.35pt] plot[domain=0:2.72,samples=100] (\x,{(exp(\x)+exp(-\x)-2)/4});
\foreach \x in {1,2,3,4,5}{\draw[draw=Navy,fill=white,line width=1.1pt] (\x,{((exp(\x)-1)/(exp(\x)+1))^2}) circle (1.85pt);}
\foreach \x in {1,1.5,2,2.29243,2.5}{\fill[Blue] (\x,{(exp(\x)+exp(-\x)-2)/4}) circle (1.85pt);}
\node[anchor=west,text=Blue] at (2.79,2.95) {$\widehat U=\sinh^2(x/2)$};
\node[anchor=west] at (3.08,.44) {$U=\tanh^2(x/2)$};
\node[anchor=west,text=slate] at (3.15,1.32) {\footnotesize limiting value $1$};
\end{tikzpicture}\CFfigureend
\captionof{figure}{\textbf{Changing the test.} For $V=(1/a+1/b)^2$ and $w=(1/a-1/b)^2$, the comparison value $2$ gives no restriction on $U$, whereas $\widehat U\le2$ forces $x\le 2\operatorname{arsinh}\sqrt2$. The two bounds use separate initial maxima. See Section~\ref{example}.}\label{fig}
\end{mpffigure}

\noindent
For expansion, reflection bounds the oscillation of the support function. Once the size diverges this gives a round limit in $C^0$. In both directions, two-sided speed bounds at the spherical scale and a two-dimensional interior estimate yield smooth convergence.

\clearpage
\CFwhere{2\enspace / \enspace A · Step 1 / Support geometry}
\section{The flow in normal coordinates}\label{normal}
\phantomsection\label{cf:guide:thm}
\CFresume{thm}{Theorem A\enspace ·\enspace Proof strategy}
A maximum principle controls shape only if it yields a curvature ratio bound at the changing scale. We obtain that bound differently for each sign.
\CFplan{Read Steps 1 and 2 first. Choose Step 3 for contraction or Step 4 for expansion. Both return to Step 2 for smooth convergence.}{%
1 & critical points & The test stays bounded by its initial maximum, \CFuse{monotone}{maximum principle}.\\
2 & curvature bounds & \CFuse{interior}{Interior estimates} give smooth limits on rescaled intervals.\\
3 & 1, $\sigma>0$ & \CFuse{contract}{Pinching and collapse}, then \CFuse{endc}{spherical convergence}.\\
4 & 1, $\sigma<0$ & \CFuse{expand}{Modify the test}, then combine reflection with \CFuse{ende}{speed control}.\\
}

\deck{The support function turns the flow into a scalar equation on the unit sphere.}
We prove Theorem~\ref{thm} for both signs together through Section~\ref{anal}. Write $\nabla$ on the evolving surface and $\nb$ on $(\Sp,\gb)$, with Laplacian \(\Lb\). A positive constant $C$ may change from line to line.

\begin{CFdefinition}{Support function and radius tensor}\label{supportdef}\label{cf:item:3}
\CFdata{At time $t$, $\Omega_t$ is the convex body with principal curvatures $a,b>0$ on its boundary. The outer normal $\nu$ ranges over the unit sphere with metric $\gb$ and covariant derivative $\nb$. The brackets denote the Euclidean inner product and $\dd$ denotes the differential.}
Choose an origin and set $s(\nu,t)=\max_{y\in\Omega_t}\ip y\nu$. Let $Y(\nu,t)$ denote the point with normal $\nu$. Differentiating $s=\ip Y\nu$ and using $\ip{\dd Y}\nu=0$ gives
\begin{equation}\label{support}
 Y=s\nu+\nb s,\qquad
 \dd Y=\rr[s]:=\nb^2s+s\gb .
\end{equation}
We identify symmetric forms with endomorphisms using $\gb$. Since $\dd Y$ inverts the differential of the Gauss map, the eigenvalues of $\rr[s]$ are $1/a,1/b$.
\end{CFdefinition}
In \fx{supportfig}, project the position vector onto the line through the origin parallel to the normal. Its remaining component lies in the tangent space.
\begin{mpffigure}
\CFfigurealt{At the support point of an ellipse the position vector splits into a normal component and the spherical gradient of the support function.}%
\begin{tikzpicture}[mpf,x=1.22cm,y=1.22cm]
\coordinate (O) at (0,0);
\coordinate (Y) at (2.12132,1.06066);
\coordinate (N) at (.848528,1.697056);
\draw[maincurve,fill=Blue!4] (0,0) ellipse (3 and 1.5);
\draw[aux] (-.15,2.19632)--(3.77,.23632);
\draw[axis] (O)--(Y);
\draw[maincurve,->] (O)--node[left=3pt] {$s\nu$} (N);
\draw[contrast,->] (N)--node[above right=0pt] {$\bar\nabla s$} (Y);
\draw[slate] (.765,1.530)--(.932,1.446)--(1.015,1.614);
\draw[maincurve,->] (Y)--++(.60,1.20) node[right] {$\nu$};
\fill (Y) circle(1.6pt) node[below=7pt] {$Y(\nu)$};
\fill (O) circle(1.4pt) node[below left] {$O$};
\node at (-1.84,.12) {$\Omega_t$};
\node[tag,anchor=west] at (4.28,1.32) {SUPPORT PLANE};
\node[anchor=west] at (4.28,.72) {$\langle y,\nu\rangle=s(\nu)$};
\draw[aux] (3.43,.41)--(4.10,.99);
\node[anchor=west] at (4.28,-.35) {$Y=s\nu+\bar\nabla s$};
\end{tikzpicture}\CFfigureend
\captionof{figure}{\textbf{The support point.} A section through the origin, the support point and its normal. The tangential displacement from the foot of the perpendicular to $Y$ is the spherical gradient of $s$.}\label{supportfig}
\end{mpffigure}

Conversely, if $\rr[s]>0$, \eqref{support} gives a strictly convex embedding with support function $s$. Indeed, along a unit-speed great circle $\gamma$ from $e$,
\[
 \frac{\dd}{\dd\theta}\ip{Y(\gamma(\theta))}e
 =-\sin\theta\,\rr[s](\gamma',\gamma')<0\qquad (0<\theta<\pi).
\]
Thus $Y(e)$ is the unique maximizer in direction $e$, and the map is an injective immersion. Every boundary point of its convex hull lies on a supporting plane, hence belongs to the image.

The identity used in this argument follows by writing \(e=\cos\theta\,\gamma-\sin\theta\,\gamma'\) in the plane of the great circle. The normal component drops out of \(\dd Y\).

\CFturn
\CFwhere{2\enspace / \enspace A · Step 1 / The scalar equation and comparison}
\lead{The scalar equation}
At fixed normal, $s_t$ is the normal velocity. Up to tangential reparametrization the equation is
\begin{equation}\label{scalar}
 s_t=\Phi(\rr[s]),\qquad \Phi(S)=-F(S^{-1}),
 \qquad \dot\Phi[Z]=a^2F_aZ_{11}+b^2F_bZ_{22}
\end{equation}
in a frame diagonalizing $S=\operatorname{diag}(1/a,1/b)$. A symmetric smooth function of two eigenvalues is smooth in the matrix entries, including at a double eigenvalue. Indeed it is even in their half-difference at fixed trace, hence smooth in the square of that half-difference, a polynomial in the entries. The derivative formula extends by continuity.

The open set $\{\rr[s]>0\}$ in $C^2(\Sp)$ contains the initial data. The linearization is strongly elliptic there, with positive coefficients on the compact initial surface. Huang \cite[Theorem~1.1]{Huang} gives local smooth existence and uniqueness. Integrating the vector field $-(\dd Y)^{-1}(\partial_tY)^\top$ on $\Sp$ recovers \eqref{flow}. Uniqueness for fixed initial data gives the maximal solution.

The splitting in \fx{supportfig} will also recover convergence of the embeddings from convergence of the support functions.

\begin{CFlemma}{\hyperref[cf:proof:4]{Order of support functions}}\label{order}\label{cf:item:4}
\CFhyp{Compare two solutions of the same flow \eqref{flow} on a common time interval, with the same origin and initially ordered supports.}
\CFcon Two smooth, strictly convex solutions preserve the initial order of their support functions. On a hemisphere the same holds if the boundary values stay ordered.
\end{CFlemma}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:4}
\CFproofhead{cf:item:4}{Lemma~\ref*{cf:item:4}}
Spheres and reflected caps become barriers once order is preserved. A time weight removes the positive zeroth-order term.
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:common-proof:66}

For two solutions their difference $z$ satisfies
\[
 z_t=A^{ij}(\nb_i\nb_j z+\gb_{ij}z),
\]
where $A$ is the average of $\dot\Phi$ on the segment joining the positive radius tensors. On each compact time interval this segment stays in a compact subset of the positive cone. Apply the maximum principle to $\e^{-Kt}z$ with $K>\sup\tr A$. Order is preserved on $\Sp$, and on any hemisphere with ordered boundary data. Order of supports is inclusion of bodies.
Indeed at a positive spatial maximum the diffusion term is nonpositive, and the zero-order coefficient becomes \(\tr A-K<0\). This excludes a first positive maximum. The segment argument requires only a compact subinterval of the common lifetime. \done

\lead{Spherical comparison}
A sphere of radius \(r\) centered at the origin has \(s=r\) and \(\rr[s]=r\gb\). By homogeneity its radius therefore satisfies
\begin{equation}\label{ode}
 r'=-F(1,1)r^{-\sigma}.
\end{equation}

The letter \(r\) in this calculation denotes a radius. Elsewhere we use \(r=a/b\) for the dimensionless curvature ratio unless explicitly specified.

\clearpage
\CFwhere{2.1--2.2\enspace / \enspace A · Step 1 / Spheres and speed}
\subsection{The time scale of a sphere}\label{spherecase}
Multiplying \eqref{ode} by \(r^\sigma\) and integrating from radius \(r_0\) gives
\[
 r^{1+\sigma}=r_0^{1+\sigma}-(1+\sigma)F(1,1)t\quad(\sigma\ne-1).
\]
For \(\sigma=-1\) integrate \(r'/r=c\) instead. Then \(r=r_0\e^{ct}\).
For $r(0)=1$ use $ct$ as the time variable. In contraction the power $r^{1+\sigma}$ decreases linearly. In expansion $r^{1-p}$ has slope $1-p$ for $p\ne1$, and $\log r$ has slope one for $p=1$. The distinction is visible in \fx{spheres}.

\begin{mpffigure}
\CFfigurealt{A sphere of initial radius one contracts to zero at ct equal to one third for sigma two. Only the expanding curve for p two diverges at ct equal to one.}%
\begin{tikzpicture}[mpf,x=10.4cm,y=.89cm]
\foreach \y in {1,2,3,4}{\draw[guide,slate!35] (0,\y)--(.92,\y);
\node[left] at (0,\y) {$\y$};}
\draw[axis] (0,0)--(1.065,0) node[right] {$ct$};
\draw[axis] (0,0)--(0,4.76) node[left] {$r$};
\foreach \t/\lab in {0/0,.33333/{\frac13},.66667/{\frac23},1/1}{\draw[aux] (\t,0)--(\t,-.08)node[below] {$\lab$};}
\draw[maincurve] plot[domain=0:1,samples=60,variable=\t] ({(1-\t*\t*\t)/3},\t);
\draw[contrast] plot[domain=0:.92,samples=30] (\x,{(1+.5*\x)^2});
\draw[maincurve,densely dotted] plot[domain=0:.92,samples=30] (\x,{exp(\x)});
\draw[maincurve] plot[domain=0:.78,samples=75] (\x,{1/(1-\x)});
\draw[Navy,fill=Gold] (.333333,0) circle(2.3pt);
\fill[Blue] (0,1) circle(1.7pt);
\node[anchor=west] at (.34,.55) {$\sigma=2$};
\node[anchor=west] at (.92,2.7) {$p=1$};
\node[anchor=west] at (.92,1.98) {$p=1/2$};
\node[anchor=east] at (.716,4.06) {$p=2$};
\end{tikzpicture}\CFfigureend
\captionof{figure}{\textbf{Spherical scales.} Exact sphere solutions starting from radius one. The contracting sphere disappears at $ct=1/3$. Of the three expanding spheres only the one with $p=2$ reaches infinite radius in finite time, at $ct=1$.}\label{spheres}
\end{mpffigure}

\subsection{A lower bound for the speed}\label{speed}

First differentiate \eqref{scalar}. With
\[
 \LL=\partial_t-\dot\Phi^{ij}\nb_i\nb_j,\qquad
 A=\tr\dot\Phi=a^2F_a+b^2F_b,
\]
we have $\LL s_t=As_t$ since $\partial_t\rr[s]=\rr[s_t]$. Since $\Phi$ has degree $-\sigma$, Euler's identity also gives
\begin{equation}\label{eqs}
 \LL\abs F=A\abs F,\qquad \LL s=As-(1+\sigma)F,\qquad
 a\sigma F\le A\le b\sigma F .
\end{equation}
For the second identity use \(\dot\Phi^{ij}\nb_i\nb_j s=-\sigma\Phi-As\). For the first one, \(\abs F\) equals either \(s_t\) or \(-s_t\) throughout the flow, so the equation for \(s_t\) applies with the same sign on both sides.

The minimum principle proves $\min\abs F(\cdot,t)\ge m_0$, the second bound in \eqref{bounds}. Spatial extrema agree in the normal and moving parametrizations.

In particular $A/(\sigma F)$ is a convex combination of $a$ and $b$ with weights $aF_a/(\sigma F)$ and $bF_b/(\sigma F)$. This observation is useful even before we have uniform control of the ellipticity constants.

\clearpage
\CFwhere{3\enspace / \enspace A · Step 1 / Evolution at a maximum}
\section{The maximum principle for the test}\label{evol}

\begin{CFlemma}{\hyperref[cf:proof:5]{Monotonicity of the two extrema}}\label{monotone}\label{cf:item:5}
\CFhyp{Assume the smooth flow \eqref{flow} and the four sign conditions in \CFuse{mpf}{the MPF definition}.}
\CFcon Along the smooth strictly convex flow, the spatial maximum of an MPF is nonincreasing and the spatial minimum of \(\abs F\) is nondecreasing.
\end{CFlemma}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:5}
\CFproofhead{cf:item:5}{Lemma~\ref*{cf:item:5}}
To control the scale-free quotient in \eqref{U}, bound its numerator above and its denominator below. At an extremum the gradient is tangent to a level set.
\CFplan{Read the speed estimate separately. Steps 1 and 2 prepare the test estimate and Step 3 joins the two bounds.}{%
1 & the speed bound and the Weingarten equation & \hyperref[cf:step:common-proof:138]{Evolution}\\
2 & Step 1 and the strict derivative signs & \hyperref[cf:step:common-proof:152]{Critical directions}\\
3 & Step 2 and (M4) & \hyperref[cf:step:common-proof:182]{First contact}\\
}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:common-proof:138}
\CFstep{1}{Evolution}
The speed estimate is already proved in Section~\ref{speed}. We turn to the test. Indices \(i,j,k,\ell\) range from 1 to 2. Repeated tensor indices are summed unless fixed. We raise indices with the induced metric \(g_{ij}\), use a semicolon for covariant differentiation and take the principal curvatures positive on a round sphere.
\par\lead{Evolution in a principal frame}We include the calculation from \cite[Lemma~4.7]{Fr} to fix the gradient coefficients. Work in the parametrization \eqref{flow} and use $L=\partial_t-\dot F^{ij}\nabla_i\nabla_j$. Dots now mean derivatives of spectral functions on symmetric matrices. In an orthonormal principal frame let $\kappa_1=a$, $\kappa_2=b$, $F_i=\partial_{\kappa_i}F$ and $U_i=(h_{kl;i})$. With $h_{ij}=-\ip{\partial_i\partial_j X}\nu$, differentiation gives
\[
 \partial_t g_{ij}=-2Fh_{ij},\qquad
 \partial_t h^i_j=\nabla^i\nabla_j F+F h^i_k h^k_j .
\]
Codazzi and the Gauss equation give
$\nabla_i\nabla_i h_{kk}-\nabla_k\nabla_k h_{ii}
=\kappa_i\kappa_k(\kappa_k-\kappa_i)$ for fixed $i,k$. Expanding $\nabla_i\nabla_i F$, commuting derivatives and using $\sum F_k\kappa_k=\sigma F$ yields, without summing in $i$,
\[
 Lh^i_i=\ddot F[U_i,U_i]+A\kappa_i+(1-\sigma)F\kappa_i^2.
\]
Consequently $Lw=C_w+\sum_i(w_i\ddot F[U_i,U_i]-F_i\ddot w[U_i,U_i])$.

\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:common-proof:152}
\CFstep{2}{Critical directions}
At a positive maximum, differentiating the test in each spatial direction puts the curvature variation in the tangent space to a level set.
Set $y=h_{11;1}$ and $z=h_{22;2}$. The relations $h_{22;i}=\alpha h_{11;i}$ and Codazzi imply
\[
 U_1=\begin{pmatrix} y&z/\alpha\\ z/\alpha&\alpha y\end{pmatrix},\qquad
 U_2=\begin{pmatrix} z/\alpha&\alpha y\\ \alpha y&z\end{pmatrix}.
\]

\lead{The direction that survives}
The relation \(0=\nabla_iw=w_a h_{11;i}+w_b h_{22;i}\) places the two diagonal entries of \(U_i\) on the line spanned by \((1,\alpha)\). For the example from the overview, compare the tangent with the level curve in \fx{tangent}.
\begin{mpffigure}
\CFfigurealt{The tangent to the level curve at one half and one has slope four. It carries both spatial variations of the curvature pair.}%
\begin{tikzpicture}[mpf,x=5.28cm,y=.94cm]
\draw[axis] (0,0)--(1.1,0) node[below] {$a$};
\draw[axis] (0,0)--(0,2.9) node[left] {$b$};
\draw[guide] (.5,0)node[below] {$1/2$}--(.5,1)--(0,1)node[left] {$1$};
\draw[aux] (0,0)--(.93,.93) node[below right] {$b=a$};
\draw[maincurve] plot[domain=.045:.724,samples=90] (\x,{\x/(1-\x)});
\draw[contrast] (.26,.04)--(.9125,2.65);
\draw[Navy,fill=Gold] (.5,1) circle (2.4pt);
\node[anchor=east] at (.662,2.34) {$w=1$};
\node[anchor=west] at (1.32,2.35) {$w=(a^{-1}-b^{-1})^2$};
\node[anchor=west] at (1.32,1.57) {$\alpha(1/2,1)=4$};
\node[anchor=west] at (1.32,.79) {$b=4a-1$ \ \ (tangent)};
\end{tikzpicture}\CFfigureend
\captionof{figure}{\textbf{The level slope.} At a critical point of $w$, each spatial derivative of the curvature pair is tangent to a level set of $w$. The Hessian $D_\alpha^2$ uses the straight tangent line, with $\alpha$ fixed at the point.}\label{tangent}
\end{mpffigure}

\CFturn
\CFwhere{3.1\enspace / \enspace A · Step 1 / From the Hessian to the signs}
\subsection{First contact and the reaction term}\label{contact}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:common-proof:182}
\CFstep{3}{First contact}
We can now apply (M4) at a putative first increase of the maximum.
At a potential positive maximum of \(w\) the principal curvatures are distinct. We have determined the diagonal directions. The remaining terms come from rotations of the principal frame.
For a symmetric perturbation $\operatorname{diag}(a,b)+tZ$, the eigenvalue issuing from $a$ is $a+tZ_{11}+\frac{t^2Z_{12}^2}{a-b}+O(t^3)$ by the quadratic formula. Interchanging indices gives the other branch. Thus
\[
 \ddot f[Z,Z]=f_{aa}Z_{11}^2+2f_{ab}Z_{11}Z_{22}
 +f_{bb}Z_{22}^2+2\frac{f_a-f_b}{a-b}Z_{12}^2 .
\]
As in \fx{tangent}, the diagonal entries contribute $D_\alpha^2 f$ times $y^2$ or $z^2/\alpha^2$. For both $i$,
$w_i(F_a-F_b)-F_i(w_a-w_b)=w_b F_a-w_a F_b$, so the off-diagonal contribution is $2B_\times(\alpha^2 y^2+z^2/\alpha^2)$. This proves
\begin{equation}\label{crit}
 Lw=C_w+E_w y^2+G_w z^2\le0 .
\end{equation}
At a first contact with $w_0+\varepsilon(1+t)$ from below, $w>0$ ensures $a<b$. The spatial Hessian is nonpositive there and $w_t\ge\varepsilon$, so $Lw\ge\varepsilon$, contradicting \eqref{crit}. Letting $\varepsilon\downarrow0$ proves \eqref{bounds}. This argument needs only continuity at umbilics. Restarting at any time gives monotonicity of both extrema.
\done
\lead{The reaction inequality for both directions}\phantomsection\label{both}
For either sign of $\sigma$, set $x=\log(b/a)>0$ and define
\begin{equation}\label{slopes}
 q=\frac{b F_b}{\sigma F},\qquad \eta=-\frac{b w_b}{\chi w},
 \qquad Q=\frac{b+a}{b-a}=\coth(x/2).
\end{equation}
All three depend only on $x$, and a prime denotes $\dd/\dd x=b\partial_b$ at fixed $a$. By Euler's identity $aF_a=\sigma F(1-q)$ and $aw_a=\chi w(1+\eta)$. Thus $0<q<1$, with $\eta<-1$ in contraction and $\eta>0$ in expansion by (M3). As $\chi F>0$, substitution into \eqref{coeff} gives
\begin{equation}\label{reaction}
 \begin{aligned}
 \frac{C_w}{\chi F w}&=a+(b-a)\{\sigma q-(1-\sigma)\eta\}\le0\\
 &\Longleftrightarrow\quad (1-\sigma)\eta-\sigma q\ge\frac{a}{b-a}=\frac{Q-1}{2}.
 \end{aligned}
\end{equation}
To see where the factor \(b-a\) enters, divide the two sums in \(C_w\) separately by their Euler factors. This gives
\[
 \frac{a^2 F_a+b^2 F_b}{\sigma F}=a+(b-a)q,\qquad
 \frac{a^2 w_a+b^2 w_b}{\chi w}=a-(b-a)\eta.
\]
The two contributions to the constant term sum to \(\sigma a+(1-\sigma)a=a\). In contraction \(\eta<-1\) forces growth of the quotient. In expansion \(\eta>0\), so increasing \(\eta\) preserves the reaction sign. The gradient terms require a separate argument.
\vfill\trail{\jump{startc}{Using the reaction sign}\hfill\jump{log}{Using both gradient signs}}

\clearpage
\CFwhere{4\enspace / \enspace A · Step 2 / Regularity and continuation}
\section{Regularity and continuation}\label{anal}
We use the two-dimensional estimate of Andrews \cite[Theorem~5]{APar}, which requires no concavity.

Both branches of the proof will first control the principal radii in units of a sphere. We record exactly what converts these bounds into compactness.
\begin{CFlemma}{\hyperref[cf:proof:6]{Interior bounds from principal radii}}\label{interior}\label{cf:item:6}
\CFhyp{Let $F$ satisfy the smooth ellipticity assumptions of \CFuse{thm}{Theorem A} and put $\Phi(r)=-F(r^{-1})$ in eigenvalue notation. Let a smooth support function $h$ satisfy on $[0,2]$
\begin{equation}\label{reg}
 h_t=\gamma\Phi(\rr[h])+\beta h,\qquad
 r_-\gb\le \rr[h]\le r_+\gb,\qquad \abs h+\abs{\nb h}\le M,
\end{equation}
with constants $\gamma,r_->0$ and $\beta\in\R$.}
\CFcon All spatial derivatives on $[1,2]$ are bounded in terms of their order, $F,\gamma,\beta,r_\pm,M$. On shorter fixed intervals the bounds also depend on the length.
\end{CFlemma}
\lead{Why the dimension matters}
In a planar chart the homogeneous extension of the support function has a Hessian comparable to its radius tensor. The two bounds on that tensor make the equation uniformly parabolic on the chart. Andrews' estimate in two space variables controls the second derivatives. Differentiating the original equation then gives linear equations to which interior Schauder estimates apply. Appendix~\ref{appa} supplies the coordinate calculation and verifies the hypotheses.
\begin{CFcorollary}{\hyperref[cf:proof:7]{Continuation before loss of curvature control}}\label{extension}\label{cf:item:7}
\CFhyp{Let the flow \eqref{flow} be smooth and strictly convex up to its maximal time $T$.}
\CFcon If \(T<\infty\) and \(0<c_1\le a\le b\le c_2<\infty\) uniformly up to \(T\), the smooth solution extends beyond \(T\).
\end{CFcorollary}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:7}
\CFproofhead{cf:item:7}{Corollary~\ref*{cf:item:7}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:common-proof:235}
The two curvature bounds allow us to apply \CFuse{interior}{the interior estimate} before taking the limit at the endpoint.
If $T<\infty$ and $a,b$ stay in a compact subinterval of $(0,\infty)$, then $s_t,s$ are bounded and $\abs{\nb s}\le\abs Y\le\max s$. The estimates on fixed time intervals ending at late slices make the uniform limit of $s$ at $T$ smooth by compactness, with positive radius tensor. The equation fixes all time derivatives at $T$. See \S\ref{normal} and Appendix~\ref{detail} for the smooth extension.
\done
\lead{What remains for Theorem A}
A bound on \(b/a\) relates both curvatures to the speed. Before rescaling, this rules out a finite endpoint with speed bounded above and away from zero. After rescaling, bounds on the normalized speed make Lemma~\ref{interior} applicable on time intervals of fixed length.
\vfill\trail{\jump{appa}{Proof of Lemma \ref*{interior}}\hfill\jump{contract}{Contraction}\hfill\jump{expand}{Expansion}}

\clearpage
\CFwhere{5.1\enspace / \enspace A · Step 3 / Contraction · Pinching}
\section{Contraction to a round point}\label{contract}
\deck{The reaction controls shape. The first harmonics locate the center.}
\subsection{Two pinching estimates}\label{startc}

\begin{CFproposition}{\hyperref[cf:proof:8]{Uniform pinching and improvement at high curvature}}\label{cpinch}\label{cf:item:8}
\CFhyp{Let a smooth closed connected strictly convex surface in $\R^3$ move inward with smooth symmetric speed $F(a,b)$ of degree $\sigma>0$ in its principal curvatures $0<a\le b$. Assume $F_a,F_b>0$ and a maximum-principle function (MPF) as in \CFuse{mpf}{Definition~\ref*{mpf}}.}
\CFcon A contracting speed with an MPF has \(\sigma>1\). There is a time-independent bound on \(b/a\), and the ratio approaches one wherever \(b\to\infty\).
\end{CFproposition}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:8}
\CFproofhead{cf:item:8}{Proposition~\ref*{cf:item:8}}
For speed control we need comparable curvatures. The reaction bounds the degree and forces $U$ to grow.
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:contraction:10}
\CFstep{1}{Degree}
First isolate the factor in the reaction term that changes sign at degree one.
Let $\sigma>0$. Then $\chi>0$ and $\eta<-1$. If $\sigma\le1$, then $(1-\sigma)\eta-\sigma q<0$, contradicting \eqref{reaction}. Thus $\sigma>1$, recovering \cite[Lemmas~5.5--5.6]{Fr}.

\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:contraction:12}
\CFstep{2}{Growth of the quotient}
Compare $U$ with $b/a-1$. Growth at least as fast as this difference will turn \eqref{bounds} into pinching.
Indeed \((\log U)'=-\sigma(\eta+q)\) and \((\log(\e^x-1))'=1+a/(b-a)\).
From \eqref{U} and the right-hand inequality in \eqref{reaction},
\[
 \left(\log\frac{U}{\e^x-1}\right)'
 = (1-\sigma)\eta-\sigma q-\frac{a}{b-a}-(1+\eta)>0 .
\]
For $b/a\ge2$ this gives $U\ge U(\log2)(b/a-1)$. Also $w(\rho,1)$ is strictly decreasing for $0<\rho<1$. If $b/a>1+\varepsilon$, then $b^\chi w((1+\varepsilon)^{-1},1)\le w_0$. Consequently
\begin{equation}\label{pin}
 b/a\le\Pi,\qquad b\le(1+\varepsilon)a+B_\varepsilon\quad(\varepsilon>0),
\end{equation}
where $\Pi=\max\{2,1+w_0^{\sigma/\chi}/(m_0 U(\log2))\}$ and
$B_\varepsilon=(w_0/w((1+\varepsilon)^{-1},1))^{1/\chi}$.
Monotonicity gives $ca^\sigma\le F\le cb^\sigma$, whence
\begin{equation}\label{compare}
 \Pi^{-1}(F/c)^{1/\sigma}\le a\le b\le\Pi(F/c)^{1/\sigma}.
\end{equation}

\begin{mpffigure}
\CFfigurealt{For Gauss curvature flow the solid quotient lies above a dashed straight line for b over a at least two.}%
\begin{tikzpicture}[mpf,x=2.14cm,y=.77cm]
\foreach \t in {1,2,3,4,5,6}{\draw[aux](\t,0)--(\t,-.08)node[below] {$\t$};}
\foreach \n in {1,2,3,4}{\draw[guide,slate!35] (1,\n)--(6,\n);\node[left] at (1,\n){$\n$};}
\draw[axis] (1,0)--(6.26,0) node[right] {$b/a$};
\draw[axis] (1,0)--(1,4.76);
\draw[maincurve] plot[domain=1:6,samples=90] (\x,{(\x-1)^2/\x});
\draw[contrast] (2,.5)--(6,2.5);
\draw[guide] (2,0)--(2,.5);
\draw[Navy,fill=Gold] (2,.5) circle (2.4pt);
\node[anchor=south east] at (4.38,2.80) {$U=(b/a-1)^2/(b/a)$};
\node[anchor=north west] at (3.92,1.33) {$(b/a-1)/2$};
\end{tikzpicture}\CFfigureend
\captionof{figure}{\textbf{The contracting quotient.} For $F=ab$ and $w=(a-b)^2$, the dashed lower bound starts at $b/a=2$. The slope estimate above applies to every contracting test, regardless of its order of vanishing at $a=b$.}\label{gaussfig}
\end{mpffigure}

\lead{Relation to the reaction equation}
For $W=F(a,b)(1/a-1/b)$, the slack $(1-\sigma)\eta-\sigma q-a/(b-a)$ in \eqref{reaction} equals $(\log(w^{(\sigma-1)/\chi}/W))'$. This links \fx{gaussfig} to the vanishing reaction term for $w=W^2$ \cite[Remarks~3.1 and~3.3]{AC}, \cite[Example~6.2]{Fr}. The additional positive term $-(1+\eta)$ gives strict growth even in that equality case.

\CFturn
\CFwhere{5.2\enspace / \enspace A · Step 3 / Contraction · Speed control}
\subsection{Speed control and collapse}\label{collapse}

\lead{A moving inner radius}

Our first task is to rule out an endpoint at which a whole ball survives. We then need a speed estimate on the shrinking scale. A single argument works in both settings.
\begin{CFlemma}{\hyperref[cf:proof:9]{A weighted form of Tso's estimate}}\label{tsostate}\label{cf:item:9}
\CFhyp{Use the contracting flow with $b/a\le\Pi$, support $s$ and $c=F(1,1)$. Put $m=1+\sigma$. Suppose $s\ge2\rho(t)>0$ on $[t_0,t_1]$ for a differentiable nonincreasing $\rho$. Adapt Tso's quotient \cite{T} by setting $\xi=F/(s-\rho)$ and $Z_\rho=\rho^m \xi$.}
\CFcon The quotient satisfies the bound
\begin{equation}\label{tso}
  Z_\rho\le\max\left\{\max_{\Sp}Z_\rho(\cdot,t_0),\,c(m\Pi/\sigma)^\sigma\right\}.
\end{equation}
\end{CFlemma}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:9}
\CFproofhead{cf:item:9}{Lemma~\ref*{cf:item:9}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:contraction:65}
At a new maximum the sign \(\rho'\le0\) is favorable. We keep the support gap in the denominator to obtain \eqref{tso}.
Apply \(\LL\) to \(F=(s-\rho)\xi\). The cross term vanishes at a spatial maximum of \(\xi\), which is also a maximum of \(Z_\rho\). Using \eqref{eqs} gives
\[
  AF=(s-\rho)\LL\xi+\xi(As-mF-\rho').
\]
Rearrangement and \eqref{compare} yield
\[
 (s-\rho)\LL \xi=\xi(m F-\rho A+\rho'),\qquad
 \LL Z_\rho\le \rho^m \xi^2\left[m-\frac{\sigma}{\Pi}(Z_\rho/c)^{1/\sigma}\right].
\]
Indeed $A\ge\sigma aF$ and $\rho^\sigma F\ge Z_\rho$. Both contributions from $\rho'\le0$ are nonpositive, including $m\rho^{m-1}\rho'\xi$ from differentiating the weight. A space-time maximum at positive elapsed time has $\LL Z_\rho\ge0$, so the bracket must be nonnegative there. This yields \eqref{tso}. \done
We use \eqref{tso} twice, first with a fixed radius, then with one tending to zero. The factor $\rho^m$ makes the bound independent of the smallest value of $\rho$ on the interval.

\clearpage
\CFwhere{5.2\enspace / \enspace A · Step 3 / Contraction · Point collapse}
\lead{Excluding a body with interior}
The bodies are nested and decreasing. Comparison with an enclosing sphere gives $T<\infty$ by \eqref{ode}. Their intersection $\Omega_T$ is nonempty by compactness. If it contained a ball of radius $2\rho>0$, take its center as origin. Then $2\rho\le s\le\max s(\cdot,0)$. With $\rho$ constant, \eqref{tso} bounds $F$ above uniformly. Equations \eqref{bounds} and \eqref{compare} give compact curvature bounds, contradicting Section~\ref{anal}. Thus $\Omega_T$ lies in an affine plane.

An empty interior still allows a disk or a segment. We now use pinching to deduce that a single vanishing width forces every diameter to vanish.

\phantomsection\label{widthpage}\lead{Two integral estimates}
We use the support-function method of Andrews \cite{AGau}, cf.\ \cite[Proposition~3.11]{Sn1}. Suppress time, write $\ell_1=1/a\ge\ell_2=1/b$, and define
\[
 \bar s=\frac1{4\pi}\int_{\Sp}s,\qquad
 z=\frac3{4\pi}\int_{\Sp}s\nu,\qquad
 \delta=\max_{\Sp}\abs{s-\bar s-\ip z\nu}.
\]

Here \(z\) is the Steiner point. The constant and linear spherical harmonics of \(s\) are precisely \(\bar s\) and \(\ip z\nu\), since \(\int_{\Sp}\nu_\alpha\nu_\beta=(4\pi/3)\delta_{\alpha\beta}\) for the three ambient components. Subtracting these terms leaves exactly the error measured by \(\delta\).
\begin{CFlemma}{\hyperref[cf:proof:10]{Width and error of spherical approximation}}\label{widthlemma}\label{cf:item:10}
\CFhyp{Assume a smooth strictly convex body with $b/a\le\Pi$. Use the radii and translation error defined immediately above. All integrals on $\Sp$ use its round area measure.}
\CFcon For every $e\in\Sp$,
\begin{equation}\label{int}\begin{gathered}
 \diam\Omega_t\le(1+\Pi)\big(s(e)+s(-e)\big),\\
 4\pi\delta\le\int_{\Sp}(\ell_1-\ell_2).
\end{gathered}\end{equation}
\end{CFlemma}
\lead{Two choices of weight}
Along a meridian the radius in the meridional direction is \(s''+s\). Integrate this expression first against \(\sin\theta\), then against \((1+\cos\theta)\sin\theta\). The first weight pairs the two poles and gives the width. The second isolates one pole and removes the linear harmonic. Appendix~\ref{appb} proves both estimates.
\lead{Collapse to a single point}
Let \(\mathsf d(t)=\diam\Omega_t\). Choose $e$ normal to a plane containing $\Omega_T$. By nested compactness, the two extrema of projection on $e$ converge to the same value. Thus the first inequality of \eqref{int} gives $\mathsf{d}(t)\to0$ and $\Omega_T=\{x_*\}$.

The second inequality of \eqref{int} will control the center after rescaling.

The averaging in the second estimate is important. The individual radii may vary greatly at this stage. We only need an integral bound for their difference relative to the mean support.
\vfill\trail{\jump{appb}{Meridian calculation}\hfill\jump{finishc}{Fixing the center}}

\clearpage
\CFwhere{5.3\enspace / \enspace A · Step 3 / Contraction · Locating the center}
\subsection{A translated sphere and its center}\label{finishc}
Take $x_*$ as origin. Then $0\le s\le \mathsf{d}(t)$ and $R^m=mc(T-t)$, where $m=1+\sigma$.

\lead{Relative error}
We have $\int_{\Sp}(\ell_1+\ell_2)=8\pi\bar s$, so $\int_{\Sp}\ell_2\le4\pi\bar s$. The area element of $M_t$ is $\ell_1\ell_2$ times that of $\Sp$. Integrating the surface divergence of $Y-s\nu$ gives $\int_{M_t}(2-s(a+b))=0$. Hence
\[
 2\int_{\Sp}\ell_1\ell_2=\int_{\Sp}s(\ell_1+\ell_2)\le8\pi \mathsf{d}(t)\bar s.
\]
Multiply the second inequality of \eqref{pin} by $\ell_1\ell_2$. Since $\ell_1-\ell_2\le\varepsilon\ell_2+B_\varepsilon\ell_1\ell_2$, \eqref{int} gives
\[
 \frac{\delta}{\bar s}\le\varepsilon+B_\varepsilon \mathsf{d}(t).
\]
First let $t\uparrow T$, then $\varepsilon\downarrow0$. This order of limits requires no control of $B_\varepsilon$ as $\varepsilon$ tends to zero.

\lead{Fixing the center}
For late $t$ the radii $r_\pm=\bar s\pm\delta$ are positive. The definition of $\delta$ gives $B_{r_-}(z)\subset\Omega_t\subset\overline B_{r_+}(z)$, with $z=z(t)$. Freeze $z$ and evolve both balls from this slice as in \fx{centers}. The inner ball must disappear by $T$ and the outer one cannot disappear before $T$. Thus $r_-\le R\le r_+$ by \eqref{ode}, so $\bar s/R\to1$ and $\delta/R\to0$. The evolved outer ball still contains the origin at $T$, giving
\[
 \abs z\le(r_+^m-R^m)^{1/m}=o(R),\qquad
 \max_{\Sp}\abs{s/R-1}\longrightarrow0 .
\]

\begin{mpffigure}
\CFfigurealt{The original surface lies between two balls about z. At extinction the smaller remaining outer ball contains the extinction point.}%
\begin{tikzpicture}[mpf,x=1cm,y=1cm]
\begin{scope}[xshift=-3.25cm]
\node[tag] at (0,1.98) {AT A FIXED TIME $t$};
\draw[contrast] (0,0) circle (1.52);
\draw[maincurve,fill=Blue!5] (0,0) ellipse(1.46 and 1.16);
\draw[slate,densely dotted,thick] (0,0) circle(1.06);
\draw[axis] (0,0)--(-.87,.606)node[midway,below left=-1pt] {$r_-$};
\draw[axis] (0,0)--(.93,1.202)node[above right=-2pt] {$r_+$};
\fill[Blue] (0,0) circle (1.65pt) node[below left] {$z$};
\draw[Navy,fill=Gold] (.67,-.23) circle(2pt)node[below] {$x_*$};
\end{scope}
\draw[axis] (-1.20,0)--(1.20,0)node[midway,above] {$t\to T$};
\begin{scope}[xshift=3.25cm]
\node[tag] at (0,1.98) {AT EXTINCTION};
\draw[contrast] (0,0) circle(.90);
\draw[aux] (0,0)--(.67,-.23);
\fill[Blue] (0,0) circle(1.65pt) node[left] {$z$};
\draw[Navy,fill=Gold] (.67,-.23) circle(2pt)node[below left=-1pt] {$x_*$};
\draw[axis] (0,0)--(.45,.779)node[above right=-1pt] {$\big(r_+^m-R^m\big)^{1/m}$};
\end{scope}
\end{tikzpicture}\CFfigureend
\captionof{figure}{\textbf{Locating the center.} Schematic comparison at a late slice. The two comparison spheres retain the same center $z=z(t)$ as they evolve. The outer one still contains the extinction point $x_*$ at time $T$.}\label{centers}
\end{mpffigure}

For the final estimate, divide \(\abs z^m\le r_+^m-R^m\) by \(R^m\). The right side becomes \((r_+/R)^m-1\to0\). Since \(\abs{s-R}\le\delta+\abs z+\abs{\bar s-R}\), all three terms are \(o(R)\).

The distinction between the two centers matters. A vanishing relative thickness controls shape about $z(t)$. The final containment gives the additional estimate $\abs{z(t)-x_*}=o(R(t))$ in the original coordinates.

\clearpage
\CFwhere{5.4\enspace / \enspace A · Step 3 / Contraction · Smooth limit}
\subsection{The spherical scale and smooth convergence}
\label{endc}
We have \(s/R\to1\) uniformly with the extinction point as origin. To control the derivatives, it remains to bound the principal radii in units of \(R\).
\lead{Two-sided speed estimate}
We use \cite[Lemma~12.2]{AM} in support coordinates. Fix $t_0<t$ and set $Z=s+m(t-t_0)F$. By \eqref{eqs}, $\LL Z=AZ$. For $y\in\Omega_{t_0}$ the function $\ip y\nu$ solves this same linear equation because its radius tensor vanishes. Initially $Z\ge\ip y\nu$. Linear comparison preserves this inequality. Taking the supremum over $y\in\Omega_{t_0}$ yields
\[
 m(t-t_0)F(\nu,t)\ge s(\nu,t_0)-s(\nu,t).
\]

For late $t$ take $t_0=2t-T$, so $t-t_0=T-t$ and $R(t_0)=2^{1/m}R(t)$. The right side of the estimate is $(2^{1/m}-1+o(1))R(t)$ uniformly, proving $F\ge C^{-1}R^{-\sigma}$. For the reverse bound apply \eqref{tso} from a fixed late time with $\rho(t)=R(t)/4$. Indeed $R/2\le s\le2R$, so $F=(s-\rho)\rho^{-m}Z_\rho\le CR^{-\sigma}$.

\begin{CFcorollary}{\hyperref[cf:proof:11]{Compactness at the extinction scale}}\label{ccompact}\label{cf:item:11}
\CFhyp{Assume the contracting hypotheses of \CFuse{thm}{Theorem A}. Let the solution shrink to $x_*$ at time $T$ with spherical scale $R=[(1+\sigma)c(T-t)]^{1/(1+\sigma)}$.}
\CFcon For late \(t\), the quantities \(R^\sigma F\), \(Ra\) and \(Rb\) are bounded above and away from zero. The ratio \(b/a\) tends uniformly to one.
\end{CFcorollary}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:11}
\CFproofhead{cf:item:11}{Corollary~\ref*{cf:item:11}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:contraction:180}
Combining the speed bounds with \CFuse{cpinch}{pinching} confines the normalized curvatures to a compact subset of the positive quadrant.
By the lower speed bound and \(F\le cb^\sigma\), $\min b\to\infty$ and \eqref{pin} implies $\max(b/a)\to1$. Moreover, \eqref{compare} puts $Ra,Rb$ in a compact subinterval of $(0,\infty)$. In the time $\tau=-\log R$, $u=s/R$ satisfies
\[
 u_\tau=c^{-1}\Phi(\rr[u])+u,\qquad \tau\longrightarrow\infty .
\]
Here $\dd\tau/\dd t=cR^{-m}$ and $\rr[u]=\rr[s]/R$ has eigenvalues $(Ra)^{-1},(Rb)^{-1}$. The support bound gives $\abs{\nb u}\le\max u$. Section~\ref{anal} on $[\tau-2,\tau]$ gives uniform bounds for every spatial derivative. Every sequence of late times admits a subsequence converging in all spatial derivatives by compactness and diagonal extraction. Its limit must be one by uniform convergence. This gives $u\to1$ in $C^\infty$. By \eqref{support}, $Y/R\to\nu$ smoothly. This proves part~\textup{(a)}.
\done
The alternative conclusion in Appendix~\ref{altproof} uses earlier pinching theorems after collapse. The argument here identifies the center directly.
\vfill\trail{\jump{thm}{Theorem A (a)}\hfill\jump{altproof}{Alternative proof}\hfill\jump{expand}{Part (b)}}

\clearpage
\CFwhere{6.1\enspace / \enspace A · Step 4 / Expansion · Gradient terms}
\section{Expansion to a round sphere}\label{expand}
\deck{The first gradient inequality controls the change of test.}
\subsection{The gradient inequalities in one variable}\label{log}
Let $\sigma=-p<0$, $\chi=-d<0$ and $V=-F>0$. Use $x,q,\eta,Q$ from \eqref{slopes}. Now $\eta>0$. Put
\[
  \mu=1-q,\qquad D=\eta+q>q,\qquad D+\mu=1+\eta .
\]

A bound on \(U\) may allow every curvature ratio. To change the test we must understand how the gradient terms depend on its slope. The variable \(D\) measures precisely the growth of the quotient, since \((\log U)'=pD\).
\begin{CFlemma}{\hyperref[cf:proof:12]{Two lower bounds for one derivative}}\label{derivlemma}\label{cf:item:12}
\CFhyp{Use $0<a<b$, the speed $F$ of degree $-p<0$ and the logarithmic variables of \CFuse{log}{the expanding test} with $\mu=1-q$ and $D=\eta+q$.}
\CFcon By \eqref{reaction} the reaction condition is $(1+p)\eta+pq\ge(Q-1)/2$. The gradient conditions are equivalent to the following lower bounds on the same logarithmic derivative
\begin{align}
 \frac{D'}D&\ge\frac{\mu'}{\mu}
 +\frac{D+\mu}{\mu}\big((p-Q)D-Q\mu\big),\label{E}\\
 \frac{D'}D&\ge\frac{q'}q
 -\frac{D-q}{q}\big((p+Q)D-Qq\big).\label{G}
\end{align}
\end{CFlemma}
\lead{How to use the inequalities}
The straight tangent in \fx{tangent} reduces each Hessian in \eqref{coeff} to a second derivative in one parameter. The resulting signed expressions are
\[
\begin{aligned}
 \Ee&=(1+\eta)q'+\mu\eta'+(1+\eta)D[Q(1+\eta)-pD],\\
 \Gg&=\eta q'-q\eta'-\eta D(pD+Q\eta).
\end{aligned}
\]
The required signs are \(\Ee\ge0\) and \(\Gg\le0\). Appendix~\ref{appc} derives the signs and factors out the positive terms.
More precisely, if $R_E(y),R_G(y)$ denote the right sides of \eqref{E}, \eqref{G} with $D$ replaced by $y$, then
\[
 \Ee=\mu D\big(D'/D-R_E(D)\big),\qquad -\Gg=qD\big(D'/D-R_G(D)\big).
\]

\lead{Which inequality matters}
Increasing $D$ improves the reaction inequality, and the right side of \eqref{G} decreases for $D>q$. The right side of \eqref{E} can increase. We next quantify how much room \eqref{E} leaves for a change of test.

\vfill\trail{\jump{appc}{Proof of Lemma \ref*{derivlemma}}\hfill\jump{subtract}{The strict gap}}

\clearpage
\CFwhere{6.2\enspace / \enspace A · Step 4 / Expansion · The strict gap}
\subsection{The gap in the reciprocal quotient}\label{subtract}
On $x>0$ the quotient $U=w^{p/d}/V$ is positive. Write
\[
 P=U^{-1},\qquad P'/P=-pD,\qquad \lambda=\lim_{x\to\infty}P(x)\ge0 .
\]
Indeed $(\log w)'=d\eta$ and $(\log V)'=-pq$. Since $w$ vanishes on the diagonal, $P$ decreases strictly from infinity to $\lambda$. We show that $P-\lambda$ is the reciprocal quotient of an admissible test. This also covers $\lambda=0$.

\lead{A strict inequality from the first gradient term}
Set $j=D/(D+\mu)$ and $h=pj/Q$. Since $0<j<1$, $0<h<p$. By \eqref{E},
\[
 \frac{j'}j=\frac{\mu}{D+\mu}\left(\frac{D'}D-\frac{\mu'}{\mu}\right)
 \ge pD-Q(D+\mu).
\]

\begin{CFlemma}{\hyperref[cf:proof:13]{Strict gap above the limiting reciprocal}}\label{gaplemma}\label{cf:item:13}
\CFhyp{For $0<a<b$, let $F<0$ have degree $\sigma=-p<0$ and its MPF $w$ degree $\chi=-d<0$. Put $x=\log(b/a)$, $q=bF_b/(\sigma F)$, $\eta=-bw_b/(\chi w)$, $D=\eta+q$, $\mu=1-q$, $Q=\coth(x/2)$ and $P=(-F)w^{-p/d}$. Write $\lambda=\lim_{x\to\infty}P$.}
\CFcon For every \(x>0\), \(h=pD/[Q(D+\mu)]\) satisfies
\begin{equation}\label{gap}
 0<h<1-\lambda/P=:\theta .
\end{equation}
\end{CFlemma}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:13}
\CFproofhead{cf:item:13}{Lemma~\ref*{cf:item:13}}
Subtracting the limiting reciprocal must preserve the gradient signs. A decreasing product measures precisely the available margin.
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:expansion:62}
\CFstep{1}{Monotone product}
The first gradient inequality \eqref{E} gives a strict sign for the derivative of \((1-h)P\). This product retains the factor needed at the endpoint.
Since \(h=pj/Q\), one has \(h'/h=j'/j-Q'/Q\). Differentiating the product gives
\[
  \frac{[(1-h)P]'}{Ph}=-pD\frac{1-h}{h}-\frac{j'}j+\frac{Q'}Q .
\]
Set $S_E=D'/D-R_E(D)\ge0$. Since $hQ(D+\mu)=pD$ and $Q'=-(Q^2-1)/2<0$, the preceding calculation gives the exact remainder
\[
 \big[(1-h)P\big]'=Ph\left[\frac{Q'}Q-\frac{\mu}{D+\mu}S_E\right]<0.
\]
The term $Q'/Q$ makes the sign strict even at equality in \eqref{E}.

\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:expansion:72}
\CFstep{2}{End value}
As \(P\to\lambda\), the decreasing product has limit \(\lambda\). Strict decrease separates every finite ratio from that limit.
If $\lambda=0$, boundedness of $h$ implies $(1-h)P\to0$. If $\lambda>0$, then
$\int_1^\infty D=\log(P(1)/\lambda)/p<\infty$. Along a sequence tending to infinity $D\to0$, hence $h\to0$ since $D+\mu=1+\eta>1$. Thus in both cases the decreasing expression tends to $\lambda$, so \((1-h)P>\lambda\). Division by \(P>0\) yields \eqref{gap}. \done
The gap can shrink to zero, as the following harmonic example shows.
\begin{mpffigure}
\CFfigurealt{The solid theta curve lies strictly above the dashed h curve for each positive x. Their gap approaches zero.}%
\begin{tikzpicture}[mpf,x=2.17cm,y=3.95cm]
\foreach \t in {0,1,2,3,4,5}{\draw[aux] (\t,0)--(\t,-.02) node[below] {$\t$};}
\foreach \y/\lab in {.5/{1/2},1/1}{\draw[guide,slate!40] (0,\y)--(5,\y);\node[left] at (0,\y) {$\lab$};}
\draw[axis] (0,0)--(5.25,0) node[right] {$x$};
\draw[axis] (0,0)--(0,1.12);
\draw[maincurve] plot[domain=0:5,samples=101] (\x,{4*exp(-\x)/(1+exp(-\x))^2});
\draw[contrast] plot[domain=0:5,samples=101] (\x,{4*exp(-\x)*(1-exp(-\x))/(1+exp(-\x))^2});
\node[anchor=west] at (1.59,.73) {$\theta=4r/(1+r)^2$};
\node[anchor=west] at (.05,.39) {$h$};
\draw[slate,<->] (.8,.47118)--(.8,.85564);
\node[left] at (.80,.655) {$\theta-h$};
\node[anchor=west] at (3.05,.66) {$h=(1-r)\theta$};
\node[anchor=west] at (3.05,.36) {$r=\e^{-x}$};
\end{tikzpicture}\CFfigureend
\captionof{figure}{\textbf{The strict gap.} For the test in \fx{fig}, the difference $\theta-h=4r^2/(1+r)^2$ tends to zero. A pointwise strict inequality suffices for the change of test. No uniform positive lower bound for the gap is required.}\label{gapfig}
\end{mpffigure}

\CFturn
\CFwhere{6.2\enspace / \enspace A · Step 4 / Expansion · What the gap controls}
\phantomsection\label{basefirst}\lead{What the gap says about $F$}
Write $f=V^{-1/p}$, so $q=bf_b/f$. Since $j-q=\eta\mu/(1+\eta)>0$, \eqref{gap} gives
\[
                    pq<pj<Q .
\]
For $p>1$ choose $1/p<\gamma<1$. Then $q<\gamma$ for large $x$. As $(\log f(\e^{-x},1))'=-(1-q)$, this gives $f(r,1)\le C r^{1-\gamma}$ near $r=0$. Symmetry and homogeneity give a continuous zero extension to the boundary. If $\lambda>0$, then $\int_1^\infty q\le\int_1^\infty D<\infty$. Integrating $(\log f(1,\e^x))'=q$ gives $f(r,1)/r\to C_*>0$ with $C_*<\infty$.
The conclusion concerns the base, even though no asymptotics of the test were prescribed.

\begin{CFproposition}{\hyperref[cf:proof:14]{A test with an unbounded quotient}}\label{transform}\label{cf:item:14}
\CFhyp{Assume a speed of degree $-p<0$ and a test of degree $-d<0$. Use the scale invariant quotient $U$ in \eqref{U} and $\lambda=\lim_{x\to\infty}1/U(x)$.}
\CFcon For every expanding MPF, \(\widehat w=w(1-\lambda U)^{-d/p}\), extended by zero at equal curvatures, is again an MPF. Its quotient tends to infinity as \(b/a\to\infty\). Consequently \(b/a\) stays bounded along the flow.
\end{CFproposition}
\lead{Why the gap is the right estimate}
For the reciprocal \(P\), subtracting \(\lambda\) forces the desired limit. It also increases the magnitude of the logarithmic derivative. Indeed
\[
 -\frac{(P-\lambda)'}{p(P-\lambda)}
    =\frac{D P}{P-\lambda}=\frac D\theta .
\]
The right side can exceed \(D\) by a large factor. We must therefore compare the change of the first gradient bound with the gain on the left of \eqref{E}. Inequality \eqref{gap} gives the exact comparison scale,
\[
                 \frac{pD}{\theta}<Q(D+\mu).
\]
When \(\lambda=0\) the two tests coincide. When \(\lambda>0\) the gain is essential even though the gap can approach zero, as in \fx{gapfig}.
\vfill\trail{\jump{changeproof}{Verification of the three signs}\hfill\jump{firstbases}{Example with \(\lambda=1\)}}

\clearpage
\CFwhere{6.3\enspace / \enspace A · Step 4 / Expansion · Changing the test}
\subsection{The modified test and uniform pinching}\label{changeproof}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:14}
\CFproofhead{cf:item:14}{Proposition~\ref*{cf:item:14}}
The quotient can stay bounded even for very elongated surfaces. Removing its reciprocal limit recovers a usable pinching estimate.
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:expansion:123}
\CFstep{1}{Preserve the signs}
If $\lambda>0$, then $\theta=1-\lambda/P$ tends to zero as $b/a\to\infty$. The strict gap in \eqref{gap} keeps it positive at every finite ratio. If $\lambda=0$, the test is unchanged.
Use $\widehat w=w\theta^{-d/p}$ from \eqref{change}, with value zero on the diagonal. It is symmetric and homogeneous of degree $-d$. Let hats denote the quantities associated with this test. Using $\widehat D=-(\log\widehat P)'/p$ gives
\begin{equation}\label{inc}
 \widehat P=P-\lambda,\qquad
 \widehat D=\frac{D}{\theta}\ge D,\qquad
 \frac{\widehat D'}{\widehat D}=\frac{D'}D+p(\widehat D-D).
\end{equation}
In particular $\widehat\eta=\widehat D-q\ge\eta>0$, proving the derivative signs and preserving the reaction inequality. From \eqref{gap} (illustrated in \fx{gapfig}),
\[
 p\widehat D<Q(D+\mu)\le Q(\widehat D+\mu).
\]
Hence $(p-Q)\widehat D<Q\mu$, and also $(p-Q)D<Q\mu$. For $p\le Q$ both inequalities are immediate. For $p>Q$ the second follows from $D\le\widehat D$. For fixed $x$, $R_E$ has degree at most two. The increment $R_E(\widehat D)-R_E(D)$ is
\[
 (\widehat D-D)\left[\frac{(p-Q)(\widehat D+D)}{\mu}+p-2Q\right]
 \le p(\widehat D-D).
\]
This is at most the gain on the left of \eqref{E} by \eqref{inc}. Both factors of the product subtracted in \eqref{G} are positive and increasing in $D>q$, so that right side can only decrease. All three signs therefore hold for the new test.

\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:expansion:141}
\CFstep{2}{New initial maximum}
Apply the maximum principle to the new test. First contact in §\ref{evol} occurs off the diagonal, so continuity at $a=b$ suffices. Appendix~\ref{umbilic} even gives $C^2$ regularity. Thus $\widehat w\le\max_{M_0}\widehat w$. Since $V\ge m_0$, the quotient $\widehat U=\widehat w^{p/d}/V$ is bounded along the flow. Yet $\widehat U=1/(P-\lambda)\to\infty$ as $x\to\infty$. This proves $b/a\le\Pi$ for some finite $\Pi$, including the umbilic case $x=0$.
\lead{Dependence on the initial surface}
The two maxima $w_0$ and $\widehat w_0$ can differ. Indeed the new estimate can be written explicitly. If $\widehat w_0=\max_{M_0}\widehat w>0$, monotonicity of $P$ yields
\[
  x\le P^{-1}\left(\lambda+\frac{m_0}{\widehat w_0^{p/d}}\right).
\]
Here $P^{-1}$ denotes the inverse function on $(\lambda,\infty)$. When $\widehat w_0=0$ the maximum principle gives $a=b$ throughout. This gives a bound for each initial surface since $\widehat w$ is continuous on the compact set of its curvature pairs. It requires no smallness of either maximum. Section~\ref{family} gives initial surfaces for which \eqref{U} alone allows every finite curvature ratio.
\done
\vfill\trail{\jump{umbilic}{Regularity at equal curvatures}\hfill\jump{lifetime}{Using pinching}}

\clearpage
\CFwhere{6.4\enspace / \enspace A · Step 4 / Expansion · Reflection}
\subsection{Reflection, lifetime and the spherical scale}\label{lifetime}
Choose the origin inside $\Omega_0$. Since $s_t=V>0$, $s$ stays positive. The ratio bound and $cb^{-p}\le V\le ca^{-p}$ give
\begin{equation}\label{ev}
 \Pi^{-1}(c/V)^{1/p}\le a\le b\le\Pi(c/V)^{1/p}.
\end{equation}
By \eqref{eqs}, $\LL V=AV$, $\LL s=As+(1-p)V$ and $0<A\le pbV$.

\lead{Reflection}
We use the reflection principle of Chow and Gulliver \cite{CG} in the form of \cite[Theorem~3.1]{McA}, as in \cite{Sn2}. Let $M=\max s(\cdot,0)$. For a unit vector $e$ and the reflection $J_e\nu=\nu-2\ip\nu e e$, compare on $\ip\nu e\ge0$ the two functions
\[
  s(\nu,t)\qquad\text{and}\qquad s(J_e\nu,t)+2M\ip\nu e .
\]
\Needspace{6\baselineskip}
Initially $\ip y\nu=\ip y{J_e\nu}+2\ip y e\ip\nu e\le s(J_e\nu,0)+2M\ip\nu e$ for $y\in\Omega_0$. Taking the supremum gives the initial order. The functions agree on the equator and solve the same equation by orthogonal invariance and $\rr[\ip\nu e]=0$. Comparison preserves their order. By \fx{mirror}, taking $e=(\nu-\nu')/\abs{\nu-\nu'}$ for distinct normals, then interchanging them, gives
\begin{equation}\label{osc}
 \abs{s(\nu,t)-s(\nu',t)}\le M\abs{\nu-\nu'},\qquad \osc s\le2M.
\end{equation}

\begin{mpffigure}
\CFfigurealt{Two normal vectors are mirror images. The chord between their tips is parallel to the reflection direction e.}%
\begin{tikzpicture}[mpf]
\begin{scope}[xshift=-3.6cm]
\draw[aux] (0,0) circle (1.43);
\draw[guide] (0,-1.62)--(0,1.56) node[above] {$e^\perp$};
\draw[maincurve,->] (0,0)--(1.144,.858)node[above right] {$\nu$};
\draw[contrast,->] (0,0)--(-1.144,.858) node[above left] {$\nu'=J_e\nu$};
\draw[slate,<->] (-1.144,.858)--(1.144,.858);
\fill (0,0)circle(1pt);
\draw[axis] (0,0)--(1.95,0) node[right] {$e$};
\end{scope}
\node[anchor=west,tag] at (-.54,.99) {CHOOSING THE REFLECTION};
\node[anchor=west] at (-.54,.30) {$e=(\nu-\nu')/\lvert\nu-\nu'\rvert$};
\node[anchor=west] at (-.54,-.48) {$2\langle \nu,e\rangle=\lvert\nu-\nu'\rvert$};
\end{tikzpicture}\CFfigureend
\captionof{figure}{\textbf{Reflecting the normals.} The chord joining two unit normals is parallel to $e$. Its length gives the factor in the Lipschitz bound \eqref{osc}. The comparison is on the hemisphere containing $\nu$.}\label{mirror}
\end{mpffigure}

\begin{CFcorollary}{\hyperref[cf:proof:15]{Relative roundness at large size}}\label{relative}\label{cf:item:15}
\CFhyp{Let $s$ be the support of the expanding flow measured from a fixed interior origin.}
\CFcon If \(\max s\to\infty\), then \(\min s\to\infty\) and \(\max s/\min s\to1\).
\end{CFcorollary}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:15}
\CFproofhead{cf:item:15}{Corollary~\ref*{cf:item:15}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:expansion:194}
The estimate \(\min s\ge\max s-2M\) gives divergence of the minimum. Thus
\(0\le\max s/\min s-1\le 2M/\min s\to0\). \hfill\(\square\)
\lead{What depends on the exponent}
For \(p\le1\) comparison spheres exist for all time. For \(p>1\) even the inner sphere blows up in finite time. We must prove unbounded growth of the surface before using the time left to fix \(R\).

\clearpage
\CFwhere{6.4\enspace / \enspace A · Step 4 / Expansion · Infinite lifetime}

\begin{CFlemma}{\hyperref[cf:proof:16]{Global existence at inverse powers up to one}}\label{global}\label{cf:item:16}
\CFhyp{Assume expansion by a speed of degree $-p$ with an MPF. Let $s$ denote support and $c=\lvert F(1,1)\rvert$.}
\CFcon If \(0<p\le1\), then \(T=\infty\), \(s/R\to1\) uniformly and the speed is comparable to \(cR^p\), with \(R\) as in Theorem~\ref{thm}.
\end{CFlemma}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:16}
\CFproofhead{cf:item:16}{Lemma~\ref*{cf:item:16}}
For powers at most one the spherical clock runs forever. Inner and outer spheres trap the flow on every finite interval.
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:expansion:205}
\CFstep{1}{Lifetime}
A finite endpoint would require a loss of curvature control by the continuation criterion.
For $z=V/s$, the quotient rule gives
\[
 \LL z=-(1-p)z^2+\frac{2}{s}\dot\Phi^{ij}(\nb_i s)(\nb_j z).
\]
If $z_-,z_+$ are the initial minimum and maximum, scalar comparison gives
\begin{equation}\label{lowp}
 \frac1{z_-^{-1}+(1-p)t}\le\frac Vs\le\frac1{z_+^{-1}+(1-p)t}.
\end{equation}
On any finite time interval the enclosing sphere bounds $s$ above. Thus $V$ stays bounded above and below there. By \eqref{ev} and continuation $T=\infty$.

\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:expansion:216}
\CFstep{2}{Choice of radius}
The bounded oscillation controls the shape. The spherical equation now fixes the scale, including the multiplicative constant in the exponential case.
For $p<1$ the inner and outer spheres from time zero have radii
$[r_0^{1-p}+(1-p)ct]^{1/(1-p)}$ for their respective initial radii $r_0$. Both are asymptotic to the $R(t)$ in the theorem. For $p=1$, comparison starting at any time shows that the minimum of $\e^{-ct}s$ is nondecreasing and the maximum nonincreasing. By \eqref{osc} their difference tends to zero, giving a common limit $R_*>0$. In both cases $s/R\to1$ uniformly, and \eqref{lowp} gives
\begin{equation}\label{v}
 0<C^{-1}\le v:=\frac{V}{cR^p}\le C
\end{equation}
for late times, since $v=(V/s)(s/R)R^{1-p}/c$.

For \(p<1\), the factor \(R^{1-p}=1+(1-p)ct\) grows linearly and cancels the decay of \(V/s\). At \(p=1\) it is identically one and \eqref{lowp} is already a two-sided constant bound. \done
\scopebox{The endpoint \(p=1\)}{Spheres of initial radii \(r_1\) and \(r_2\) remain in the same ratio for all time. Sphere comparison alone cannot make that ratio approach one. The oscillation estimate \eqref{osc} identifies a common limiting radius after division by \(\e^{ct}\).}
\vfill\trail{\jump{ende}{Smooth convergence for \(0<p\le1\)}\hfill\jump{highp}{Finite lifetime for \(p>1\)}}

\clearpage
\CFwhere{6.5\enspace / \enspace A · Step 4 / Expansion · Finite lifetime}
\subsection{The speed at the finite blow-up time}\label{highp}

Assume $p>1$. An inscribed sphere of radius $r_0$ becomes infinite after $r_0^{1-p}/((p-1)c)$ units of time, so $T<\infty$. We must exclude breakdown at bounded size and prove \eqref{v}.

\lead{The upper bound} Fix $t_1<T$ and write $L=\max s(\cdot,t_1)$. On $[0,t_1]$ one has $L\le2L-s\le2L$. At a spatial maximum of $z=V/(2L-s)$,
\[
  (2L-s)\LL z=z\big(2LA-(p-1)V\big).
\]
At a space-time maximum after time zero this implies
\[
 p-1\le 2Lp b\le 2Lp\Pi(c/V)^{1/p}.
\]
Thus $V\le C L^p$ there, and $z\le CL^{p-1}$. An initial maximum gives $z\le\max V(\cdot,0)/L$. Since $L\ge M>0$, in either case $\max V(\cdot,t_1)\le C L^p$ with a constant independent of $t_1$.

If $\max s$ stayed bounded, then \eqref{bounds}, \eqref{ev} and continuation would contradict maximality. Thus $\max s\to\infty$ by monotonicity, and $\min s\to\infty$ by \eqref{osc}. We can now compare blow-up times from each slice,
\[
 \frac{(\max s)^{1-p}}{(p-1)c}\le T-t\le\frac{(\min s)^{1-p}}{(p-1)c}.
\]
Thus $\min s\le R\le\max s$ for $R=[(p-1)c(T-t)]^{-1/(p-1)}$. Hence $\abs{s-R}\le 2M$ and $v\le C$ for late times.

\lead{Why the order of the comparisons matters}
An outer sphere blowing up at time \(t_{\rm out}\) bounds the body until that time. Since the actual size tends to infinity, \(t_{\rm out}\le T\). An inner sphere blowing up at \(t_{\rm in}\) forces \(T\le t_{\rm in}\). The exponent \(1-p<0\) reverses the order when we recover radii from the two times.
\begin{CFlemma}{\hyperref[cf:proof:17]{A positive lower bound at finite blow-up}}\label{lower}\label{cf:item:17}
\CFhyp{Assume an expanding speed $-V$ of degree $-p$, an MPF and $R=[(p-1)c(T-t)]^{-1/(p-1)}$.}
\CFcon For \(p>1\) the normalized speed \(v=V/(cR^p)\) is bounded away from zero on all sufficiently late slices.
\end{CFlemma}
The support estimate gives \(u=s/R\to1\). We exploit this convergence by combining \(v\) with \(1-u\) so that the resulting evolution has a positive right side whenever the combination is small.
\vfill\trail{\jump{lowerproof}{Proof of Lemma \ref*{lower}}\hfill\jump{ende}{Conclusion of part (b)}}

\clearpage
\CFwhere{6.5\enspace / \enspace A · Step 4 / Expansion · Barrier and smooth limit}
\phantomsection\label{lowerproof}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:17}
\CFproofhead{cf:item:17}{Lemma~\ref*{cf:item:17}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:expansion:261}
For \(p>1\) the comparison sphere diverges in finite time. The lower speed estimate must compensate for the same power of its radius as the upper estimate.
The support already satisfies \(s/R\to1\), and \(v=V/(cR^p)\) is bounded above. We need \(v\) bounded away from zero.
Set $\tau=\log R$, $u=s/R$ and
\[
 \mathcal D=\partial_\tau-\frac{\dot\Phi^{ij}}{cR^{p-1}}\nb_i\nb_j,\qquad
 \mathcal B=\frac{A}{cR^{p-1}}\le p\Pi v^{1-1/p}.
\]
Here $\dot\Phi$ is evaluated at $\rr[s]$. The estimate uses $A\le pbV$ and \eqref{ev}. Since $\dd\tau/\dd t=cR^{p-1}$, the equations for $s,V$ give
\[
 \mathcal D u=(\mathcal B-1)u-(p-1)v,\qquad
 \mathcal D v=(\mathcal B-p)v .
\]
Thus $Z=v+1-u$ satisfies
\[
 \mathcal D Z=(1-\mathcal B)(1-Z).
\]
Choose $0<\delta<1/4$ with $p\Pi(3\delta)^{1-1/p}<1/2$. This uses $p>1$. Choose $\tau_0$ so that $\abs{1-u}\le\delta/2$ thereafter. Wherever $Z\le2\delta$, we have $v<3\delta$ and $\mathcal D Z>1/4$. Initially $Z\ge-\delta/2$. A first contact from above with
$\min\{-\delta+(\tau-\tau_0)/8,\,2\delta\}$ would give $\mathcal D Z\le1/8$ using the left time derivative even at the corner. Thus eventually $Z\ge2\delta$ and $v\ge3\delta/2$, proving \eqref{v}.

Figure~\ref{barrierfig} shows the two parts of the comparison. Only positivity of the diffusion matrix at a possible contact is needed. Uniform bounds for the normalized radii follow \emph{after} this comparison.
\done
\begin{mpffigure}
\CFfigurealt{The lower comparison function starts at minus delta, climbs with slope one eighth to two delta in time twenty-four delta and then stays there. The differential inequality prevents a first contact from above.}%
\begin{tikzpicture}[mpf,x=1mm,y=1mm]
\fill[Result] (0,0)--(64,24)--(100,24)--(100,31)--(0,31)--cycle;
\draw[axis] (-1,8)--(109,8) node[right] {\(\tau-\tau_0\)};
\draw[axis] (0,-2)--(0,33);
\draw[guide] (0,24)--(64,24)--(64,8);
\draw[maincurve] (0,0)--(64,24)--(100,24);
\draw[Navy,fill=Gold] (64,24) circle(1.7pt);
\node[left] at (0,24) {\(2\delta\)};
\node[left] at (0,8) {\(0\)};
\node[left] at (0,0) {\(-\delta\)};
\node[below] at (64,8) {\(24\delta\)};
\node[Navy,anchor=west] at (4,20) {\(\mathcal D Z>1/4\) if \(Z\le2\delta\)};
\node[anchor=west] at (37,12) {slope \(1/8\)};
\node[Navy] at (82,28) {\(Z\ge2\delta\)};
\end{tikzpicture}\CFfigureend
\captionof{figure}{\textbf{The lower barrier.} The solid line has slope \(1/8\) until the marked corner and zero afterwards. The shading indicates where \(Z\) must lie. At the corner the left derivative suffices.}\label{barrierfig}
\end{mpffigure}
\phantomsection\label{ende}
\lead{Conclusion for every $p>0$}
For all $p>0$, $R\to\infty$, $u=s/R\to1$ uniformly, and \eqref{ev} and \eqref{v} bound $Ra,Rb$ above and away from zero. The bodies exhaust space since $\min s\to\infty$. In time $\tau=\log R$ the equation is
\[
 u_\tau=c^{-1}\Phi(\rr[u])-u .
\]
By \eqref{osc}, $\abs{\nb u}\le M/R$, and $\rr[u]$ has eigenvalues $(Ra)^{-1},(Rb)^{-1}$. Section~\ref{anal} applied on $[\tau-2,\tau]$ gives uniform bounds of every order on late slices. Thus $u\to1$ smoothly and $(Y-o)/R=u\nu+\nb u-o/R\to\nu$ smoothly for each fixed $o$. This proves part~\textup{(b)}.\hfill$\square$

\vfill\trail{\jump{thm}{Theorem A (b)}\hfill\jump{context}{Scope}\hfill\jump{example}{Examples}}

\clearpage
\CFwhere{7\enspace / \enspace Scope and earlier results}
\begingroup\fontsize{11.6}{14.7}\selectfont\setdisplay
\section{Scope of the criterion}\label{context}
Theorem~\ref{thm} turns one test on the positive quadrant into a conclusion for every smooth closed strictly convex initial surface. The overlap with known results depends on the homogeneity.

\lead{Classical examples}
Table~\ref{tests} lists three tests that motivated the criterion, up to positive constant factors.

\begin{center}
\captionof{table}{Classical speeds and their maximum-principle functions.}\label{tests}
\small\renewcommand{\arraystretch}{1.19}
\begin{tabular}{@{}lll@{}}
\toprule
Speed $F$ & Test $w$ & Source\\
\midrule
$ab$ & $(a-b)^2$ & Andrews \cite{AGau}\\
$a^2+b^2$ & $(a-b)^2(a+b)/(ab)$ & Schn\"urer \cite{Sn1}\\
$-(ab)^{-1}$ & $(a^{-1}-b^{-1})^2$ & Schn\"urer \cite{Sn2}\\
\bottomrule
\end{tabular}
\end{center}

For $K=ab$ and $H=a+b$, see Andrews and Chen \cite[Theorem~1.1]{AC} for $K^{\sigma/2}$, $1\le\sigma\le2$, and Schulze and Schn\"urer \cite[Appendix, Theorem~A.1]{Sz2} for $H^\sigma$, $1\le\sigma\le5$. For surfaces the result of Brendle, Choi and Daskalopoulos \cite[Theorem~1]{BCD} yields round limits for $K^\beta$, $\beta>1/4$. At $\beta=1/4$ ellipsoids may occur. Our contracting criterion requires $2\beta>1$ for these speeds.

Appendix~\ref{altproof} explains how the estimates of \cite{ASurf,AM} can finish the proof once the two bounds in \eqref{pin} and point collapse are known. Further convergence results under initial pinching, including nonhomogeneous speeds, appear in \cite[Theorem~1.3]{McC}. Here the bound $\Pi$ is derived from the initial data and may be arbitrarily large.

\lead{Inverse powers up to one}
For $V=-F$ and $f=V^{-1/p}$, the base $f$ is symmetric, positive and homogeneous of degree one, with $f_i=V^{-1/p-1}F_i/p>0$. Put $\widetilde f=2c^{1/p}f$. Then $\widetilde f(1,1)=2$ and $\widetilde f^{-p}=V/(2^pc)$. In time $t'=2^pc\,t$ this is precisely the normalization of \cite[Assumption~1.1]{LW1}. For $0<p\le1$, their Theorem~1.2 gives round convergence for this entire class. See also \cite[Theorem~1.2]{W} for a pinching estimate under inverse concavity hypotheses.

\lead{Inverse powers above one}
For a concave base the boundary conclusion of Section~\ref{subtract} puts these flows within Gerhardt's theorem \cite[Theorem~1.2]{Ge}. See also Scheuer \cite[Assumption~1.1 and Theorem~1.2]{Sc}. Kr\"oner and Scheuer \cite[Theorem~1.3]{KS} allow nonconcave bases under a pinching condition which in our setting reads
\[
 \frac{(b-a)^2}{2(a+b)^2}<c_0(f,2,p)<\tfrac12
\]
on the initial surface, with $c_0$ sufficiently small. The bases in Section~\ref{family} are neither concave nor inverse concave. No initial pinching is required here. At the short-axis endpoint in \fx{ellipsoid} the ratio is $(1-L^{-2})^2/[2(1+L^{-2})^2]\to1/2$, exceeding any fixed admissible $c_0$ for large $L$.

For $V=H^{-p}$ with $p>1$, $q=b/(a+b)\to1$, contradicting $pq<Q\to1$ from Section~\ref{subtract}. This is consistent with the loss of convexity discussed in \cite[\S4]{KS}.

\clearpage
\endgroup
\CFwhere{8.1\enspace / \enspace Examples · The harmonic base}
\section{Examples of expanding speeds}\label{example}
\deck{A bounded quotient and failure of concavity can occur together.}
\subsection{Bounded quotients and nonconcave bases}\label{firstbases}
Section~\ref{family} combines the two features illustrated below.

\lead{The finite limit in Figure~\ref{fig}}
Take $V=(1/a+1/b)^2$ and $w=(1/a-1/b)^2$. Here $p=d=2$. With $r=a/b\in(0,1)$, the test has degree \(-2\) and satisfies (M1)--(M3).

With \(r'=-r\), the logarithmic derivatives follow by writing \(V=a^{-2}(1+r)^2\) and \(w=a^{-2}(1-r)^2\) at fixed \(a\). Thus
\[\begin{gathered}
 q=\frac r{1+r},\quad \eta=\frac r{1-r},\quad
 (1+p)\eta+pq-\frac{Q-1}{2}=\frac{4r}{1-r^2},\\
 \Ee=-\Gg=\frac{8r^3}{(1-r)^4(1+r)^2}.
\end{gathered}\]
Thus the test satisfies all four conditions. In this example $\lambda=1$ and
\[
 U=\left(\frac{b-a}{b+a}\right)^2,\quad
 \widehat w=w\,\frac{(b+a)^2}{4ab},\quad
 \widehat U=\frac{(b-a)^2}{4ab}.
\]

Here $f=ab/(a+b)$ has Hessian $-2(b,-a)^{\mathsf T}(b,-a)/(a+b)^3$ and vanishes on the axes. Thus Gerhardt's theorem applies. Also $j=2r/(1+r)$, from which the two curves in \fx{gapfig} follow directly.

\lead{Reading the curves in Figure~\ref{fig}}
Put \(k=b/a=\e^x\). The two expressions simplify to
\[
 U=\left(\frac{\e^x-1}{\e^x+1}\right)^2=\tanh^2(x/2),\qquad
 \widehat U=\frac{\e^x+\e^{-x}-2}{4}=\sinh^2(x/2).
\]
Since \(\sinh(x/2)\) is increasing on \(x\ge0\), the comparison value two cuts the second graph at \(x=2\operatorname{arsinh}\sqrt2\). The first graph stays below one. This is a comparison of the information contained in two bounds, each obtained from its own initial data.
\scopebox{The role of this example}{The harmonic base already falls under Gerhardt's theorem. Its purpose here is to isolate the failure of the original quotient. The next example isolates failure of concavity. We then combine both features.}
\vfill\trail{\jump{fig}{Quotients}\hfill\jump{gapfig}{Strict gap}\hfill\jump{family}{Combined example}}

\clearpage
\CFwhere{8.1\enspace / \enspace Examples · An oscillating base}
\phantomsection\label{duality}

\begin{CFdefinition}{Dual base and inverse concavity}\label{dualdef}\label{cf:item:18}
\CFdata{Let $a,b>0$ denote the two principal curvatures. The function $f$ is defined on their positive quadrant and the star denotes reciprocation of both arguments and value.}
The dual of a positive degree-one base \(f\) is \(f_*(a,b)=1/f(1/a,1/b)\). We call \(f\) inverse concave if \(f_*\) is concave.
\end{CFdefinition}
\lead{A second-derivative test}
For a positive symmetric degree-one base, $q=bf_b/f$ gives
\[
 \frac{b^2 f_{bb}}{f}=q'-q(1-q),\qquad
 \frac{b^2(f_*)_{bb}}{f_*}=-q'-q(1-q),\qquad
 f_*(a,b)=\frac{1}{f(1/a,1/b)}.
\]
Indeed the dual is $ab/f(a,b)$ by symmetry and homogeneity, so its logarithmic slope is $1-q$. A positive value of the first or second expression rules out concavity or inverse concavity, respectively.
\lead{An oscillating base with $\lambda=0$}
Take $p=11/10$ and

\[
 f=\sqrt{ab}\,\e^{g(x)},\qquad g(x)=\frac{1-\cos(30x)}{3000},
 \qquad w=\frac{(a-b)^2}{(ab)^{3/2}} .
\]
Evenness of $g$ gives symmetry. The base has degree one and $q=bf_b/f=1/2+g'\in[0.49,0.51]$, so $F_a,F_b>0$. We have $\eta=Q-1/2$, $D=Q+g'$ and $\abs{q'}\le0.30$. The reaction inequality follows from $\eta>(Q-1)/2$. Here $\eta'=-(Q^2-1)/2$ and $0.99Q\le D\le1.01Q$. For the positive term in $\Ee/(1+\eta)$ use
\[
 Q(1+\eta)-pD\ge (1.5-1.1\cdot1.01) Q .
\]
Moreover $\mu/[2(1+\eta)]\le0.17$ and $q/(2\eta)\le0.51$. The formulas in Section~\ref{log} now yield
\begin{align*}
 \frac{\Ee}{1+\eta}
 &\ge-0.30-0.17(Q^2-1)+0.99(1.5-1.1\cdot1.01)Q^2>0,\\
 \frac{\Gg}{\eta}
 &\le0.30+0.51(Q^2-1)-1.1(0.99Q)^2<0 .
\end{align*}
This proves (M4). Also $b^2 f_{bb}/f=q'-q(1-q)=1/20$ at $x=0$. For the dual $1/f(1/a,1/b)$, replace $g$ by $-g$ and evaluate at $x=\pi/30$ to get the same positive value. Thus $f$ is neither concave nor inverse concave. Here $d=1$ and
\[
 U=(wf)^p=\big[4\sinh^2(x/2)\,\e^{g(x)}\big]^p\longrightarrow\infty .
\]
Thus $\lambda=0$ and the original test already bounds the ratio. This example does not need the modification in \eqref{change}.

\clearpage
\CFwhere{8.2\enspace / \enspace Examples · Long ellipsoids}
\subsection{A nonconcave family with bounded quotient}\label{family}
We now combine $p=2$, a bounded original quotient and a test outside the earlier asymptotic conditions. Fix $0<\varepsilon\le1/100$. For signed $x=\log(b/a)$ define
\begin{equation}\label{bump}
 \varphi(z)=
 \begin{cases}
 z^2\exp[-1/(1-z^2)],& |z|<1,\\
 0,& |z|\ge1,
 \end{cases}
 \quad f_\varepsilon(a,b)=\frac{ab}{a+b}\exp\!\big(\varepsilon^2\varphi(x/\varepsilon)\big).
\end{equation}
Set
\begin{equation}\label{famtest}
 F=-f_\varepsilon^{-2},\qquad w=(a^{-1/2}-b^{-1/2})^2 .
\end{equation}
The bump is smooth and even. All one-sided derivatives from the interior vanish at $\pm1$, since each is an exponential times a polynomial in $z$ and $(1-z^2)^{-1}$. Thus $f_\varepsilon$ is smooth, positive, symmetric and homogeneous of degree one. We verify ellipticity and (M4) below.

\lead{The old asymptotics}
The test has $\chi=-1$, is symmetric, and satisfies (M1)--(M3) by differentiation. For $0<a<b$, writing $\Delta=a^{-1/2}-b^{-1/2}>0$, we have $w_a=-a^{-3/2}\Delta$, $w_b=b^{-3/2}\Delta$ and $\alpha=(b/a)^{3/2}$. In particular $\alpha(r,1)=r^{-3/2}$ with $r=a/b$. This has neither of the leading orders $r^{-1}$ and $r^{-2}$ in \cite[Definition~8.2]{Diss}. Thus the four conditions admit strictly more tests. Section~\ref{rational} proves that this very speed also admits a rational test satisfying the older condition.

\lead{Where the original bound fails}
For $x\ge\varepsilon$ we have $P=V/w^2=(1+r)^2/(1-\sqrt r)^4$. Hence $\lambda=1$. In fact $U=(1-\sqrt r)^4 \exp(2\varepsilon^2\varphi(x/\varepsilon))/(1+r)^2$ for all $x>0$. Once ellipticity is verified, $P'/P=-2D<0$ implies $U<1$ throughout.

Take an ellipsoid with semiaxes $(L,1,1)$, $L\ge2$ (\fx{ellipsoid}). At a short-axis endpoint the curvature pair is $(L^{-2},1)$ and at a long-axis endpoint it is $(L,L)$. Indeed for the level surface of $X_1^2/L^2+X_2^2+X_3^2$ the second fundamental form is the restriction of the ambient Hessian to the tangent plane divided by the gradient length. Consequently
\[
 \frac{w_0^2}{m_0}\ \ge\ \frac{L^2(L-1)^4}{4}\ \ge\ 1,
\]
since $w=(L-1)^2$ at the first point and $V=4/L^2$ at the second. Thus \eqref{U} allows every finite ratio, while the transformed test gives a finite bound.

\begin{mpffigure}
\CFfigurealt{The short axis endpoint gives curvatures L to the power minus two and one. The long axis endpoint has two equal curvatures L.}%
\begin{tikzpicture}[mpf,x=1.2cm,y=1.2cm]
\draw[maincurve,fill=Blue!4] (0,0) ellipse(3.55 and 1.21);
\draw[aux] (-3.55,0)--(3.55,0);
\draw[aux] (0,-1.21)--(0,1.21);
\draw[guide] (0,1.21) arc[start angle=90,end angle=270,x radius=.54,y radius=1.21];
\draw[aux] (0,1.21) arc[start angle=90,end angle=-90,x radius=.54,y radius=1.21];
\fill[Blue] (0,1.21)circle(2.35pt);
\draw[aux] (0,1.21)--(-.68,1.72)--(-1.15,1.72) node[left] {$(L^{-2},1)$};
\draw[Navy,fill=white,line width=1.25pt] (3.55,0)circle(2.65pt);
\draw[aux] (3.68,0)--(4.36,0) node[right] {$(L,L)$};
\node at (1.92,-.27) {$L$};
\node at (-.32,.52) {$1$};
\end{tikzpicture}\CFfigureend
\captionof{figure}{\textbf{Ellipsoidal initial data.} Curvature pairs at two points of a prolate ellipsoid. The blue dot gives a lower bound for $w_0$. The outlined circle gives an upper bound for $m_0$. The labels are principal curvature pairs.}\label{ellipsoid}
\end{mpffigure}

\clearpage
\CFwhere{8.3\enspace / \enspace Examples · Two concavity obstructions}

\subsection{Verification on the positive quadrant}\label{verify}
\begin{CFproposition}{\hyperref[cf:proof:19]{Round convergence without either concavity}}\label{familyclaim}\label{cf:item:19}
\CFhyp{Use the compactly supported perturbation in \eqref{famtest} on the full positive quadrant, with parameter $\varepsilon$.}
\CFcon For \(0<\varepsilon\le1/100\), the speed in \eqref{famtest} has \(F_a,F_b>0\) and admits the displayed MPF. Neither \(f_\varepsilon\) nor its dual is concave. Every smooth closed strictly convex initial surface has the expanding limit of Theorem~\ref{thm} with \(p=2\).
\end{CFproposition}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:19}
\CFproofhead{cf:item:19}{Proposition~\ref*{cf:item:19}}
A small perturbation can preserve the MPF inequalities while changing second derivatives. This separates the test from concavity.
\CFplan{The sign checks and the concavity checks can be read independently. Only the first is needed for convergence.}{%
1 & the perturbation bounds and \CFuse{bumpcheck}{Appendix D} & \hyperref[cf:step:examples:170]{Admissibility}\\
2 & the explicit base and its dual & \hyperref[cf:step:examples:174]{Second derivatives}\\
}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:examples:170}
\CFstep{1}{Admissibility}
The perturbation must preserve ellipticity of the speed and the three evolution signs of the test simultaneously. We use \CFuse{bumpcheck}{Appendix D} for these comparisons.
Outside the bump, the logarithmic slope \(q=bf_b/f\) is the harmonic slope \(q_0=r/(1+r)\). The first gradient expression reduces to a positive multiple of \((1-y^2)^2+7y^4\), where \(y=\eta=1/(\e^{x/2}-1)\). The second has the opposite sign.

Inside the bump the change in \(q\) is small, although its derivative need not be small. Here \(y\ge199\), and cubic terms in the gradient estimates dominate the error from \(q'\). Appendix~\ref{appd} gives the bounds and checks the reaction term and ellipticity. Theorem~\ref{thm} then gives convergence. The concavity checks below locate the example among known results.
\clearpage\CFwhere{8.3\enspace / \enspace Examples · The second derivatives}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:examples:174}
\CFstep{2}{Second derivatives}
We can now apply \CFuse{thm}{Theorem A(b)}. To see why the concavity criteria give less here, evaluate the second variations of the speed and its dual separately.
As indicated in \fx{bumpfig}, at $x=0$ one has $q'-q(1-q)=2/\e-1/2>0$. At $x=\varepsilon/\sqrt2$, $\varphi''(1/\sqrt2)=-18/\e^2$, hence $-q'-q(1-q)\ge18/\e^2-1/4>0$. By the dual identities on p.~\pageref{duality}, neither $f_\varepsilon$ nor its dual is concave.

\begin{mpffigure}
\CFfigurealt{The second derivative of the bump is positive at zero and negative at one over the square root of two.}%
\begin{tikzpicture}[mpf,x=10.6cm,y=.40cm]
\draw[axis] (0,-2.8)--(0,5.93) node[left] {$\varphi''$};
\draw[axis] (0,0)--(1.055,0) node[right] {$z$};
\foreach \n in {-2,2,4}{\draw[aux](-.006,\n)--(0,\n)node[left]{$\n$};}
\draw[maincurve] plot coordinates {
(0.00000,0.735759) (0.00400,0.735688) (0.00800,0.735476) (0.01200,0.735123) (0.01600,0.734628)
(0.02000,0.733992) (0.02400,0.733214) (0.02800,0.732294) (0.03200,0.731233) (0.03600,0.730028)
(0.04000,0.728681) (0.04400,0.727192) (0.04800,0.725558) (0.05200,0.723782) (0.05600,0.721860)
(0.06000,0.719795) (0.06400,0.717584) (0.06800,0.715228) (0.07200,0.712725) (0.07600,0.710076)
(0.08000,0.707279) (0.08400,0.704334) (0.08800,0.701240) (0.09200,0.697997) (0.09600,0.694603)
(0.10000,0.691058) (0.10400,0.687361) (0.10800,0.683511) (0.11200,0.679508) (0.11600,0.675349)
(0.12000,0.671035) (0.12400,0.666564) (0.12800,0.661935) (0.13200,0.657146) (0.13600,0.652198)
(0.14000,0.647088) (0.14400,0.641816) (0.14800,0.636379) (0.15200,0.630778) (0.15600,0.625009)
(0.16000,0.619073) (0.16400,0.612967) (0.16800,0.606691) (0.17200,0.600241) (0.17600,0.593618)
(0.18000,0.586820) (0.18400,0.579844) (0.18800,0.572689) (0.19200,0.565353) (0.19600,0.557835)
(0.20000,0.550132) (0.20400,0.542244) (0.20800,0.534167) (0.21200,0.525900) (0.21600,0.517441)
(0.22000,0.508788) (0.22400,0.499939) (0.22800,0.490892) (0.23200,0.481644) (0.23600,0.472193)
(0.24000,0.462537) (0.24400,0.452674) (0.24800,0.442601) (0.25200,0.432316) (0.25600,0.421816)
(0.26000,0.411099) (0.26400,0.400162) (0.26800,0.389003) (0.27200,0.377618) (0.27600,0.366006)
(0.28000,0.354164) (0.28400,0.342088) (0.28800,0.329776) (0.29200,0.317225) (0.29600,0.304431)
(0.30000,0.291393) (0.30400,0.278107) (0.30800,0.264569) (0.31200,0.250777) (0.31600,0.236727)
(0.32000,0.222416) (0.32400,0.207842) (0.32800,0.193000) (0.33200,0.177887) (0.33600,0.162500)
(0.34000,0.146835) (0.34400,0.130890) (0.34800,0.114659) (0.35200,0.098141) (0.35600,0.081331)
(0.36000,0.064225) (0.36400,0.046820) (0.36800,0.029113) (0.37200,0.011099) (0.37600,-0.007225)
(0.38000,-0.025863) (0.38400,-0.044818) (0.38800,-0.064095) (0.39200,-0.083697) (0.39600,-0.103628)
(0.40000,-0.123891) (0.40400,-0.144490) (0.40800,-0.165430) (0.41200,-0.186713) (0.41600,-0.208344)
(0.42000,-0.230326) (0.42400,-0.252663) (0.42800,-0.275357) (0.43200,-0.298413) (0.43600,-0.321835)
(0.44000,-0.345624) (0.44400,-0.369785) (0.44800,-0.394321) (0.45200,-0.419234) (0.45600,-0.444528)
(0.46000,-0.470205) (0.46400,-0.496267) (0.46800,-0.522717) (0.47200,-0.549558) (0.47600,-0.576790)
(0.48000,-0.604416) (0.48400,-0.632437) (0.48800,-0.660853) (0.49200,-0.689667) (0.49600,-0.718878)
(0.50000,-0.748486) (0.50400,-0.778490) (0.50800,-0.808891) (0.51200,-0.839686) (0.51600,-0.870873)
(0.52000,-0.902451) (0.52400,-0.934415) (0.52800,-0.966763) (0.53200,-0.999489) (0.53600,-1.032589)
(0.54000,-1.066056) (0.54400,-1.099883) (0.54800,-1.134062) (0.55200,-1.168584) (0.55600,-1.203438)
(0.56000,-1.238614) (0.56400,-1.274097) (0.56800,-1.309875) (0.57200,-1.345931) (0.57600,-1.382248)
(0.58000,-1.418807) (0.58400,-1.455587) (0.58800,-1.492563) (0.59200,-1.529713) (0.59600,-1.567006)
(0.60000,-1.604415) (0.60400,-1.641905) (0.60800,-1.679442) (0.61200,-1.716987) (0.61600,-1.754497)
(0.62000,-1.791927) (0.62400,-1.829229) (0.62800,-1.866348) (0.63200,-1.903228) (0.63600,-1.939807)
(0.64000,-1.976016) (0.64400,-2.011785) (0.64800,-2.047036) (0.65200,-2.081684) (0.65600,-2.115640)
(0.66000,-2.148807) (0.66400,-2.181081) (0.66800,-2.212350) (0.67200,-2.242495) (0.67600,-2.271387)
(0.68000,-2.298889) (0.68400,-2.324852) (0.68800,-2.349120) (0.69200,-2.371524) (0.69600,-2.391883)
(0.70000,-2.410004) (0.70400,-2.425683) (0.70800,-2.438699) (0.71200,-2.448820) (0.71600,-2.455797)
(0.72000,-2.459365) (0.72400,-2.459243) (0.72800,-2.455135) (0.73200,-2.446723) (0.73600,-2.433673)
(0.74000,-2.415633) (0.74400,-2.392230) (0.74800,-2.363072) (0.75200,-2.327745) (0.75600,-2.285818)
(0.76000,-2.236839) (0.76400,-2.180336) (0.76800,-2.115819) (0.77200,-2.042782) (0.77600,-1.960702)
(0.78000,-1.869043) (0.78400,-1.767260) (0.78800,-1.654801) (0.79200,-1.531113) (0.79600,-1.395648)
(0.80000,-1.247871) (0.80400,-1.087267) (0.80800,-0.913354) (0.81200,-0.725697) (0.81600,-0.523921)
(0.82000,-0.307730) (0.82400,-0.076930) (0.82800,0.168545) (0.83200,0.428607) (0.83600,0.702978)
(0.84000,0.991149) (0.84400,1.292343) (0.84800,1.605458) (0.85200,1.929020) (0.85600,2.261117)
(0.86000,2.599341) (0.86400,2.940720) (0.86800,3.281649) (0.87200,3.617828) (0.87600,3.944205)
(0.88000,4.254931) (0.88400,4.543343) (0.88800,4.801977) (0.89200,5.022638) (0.89600,5.196531)
(0.90000,5.314494) (0.90400,5.367345) (0.90800,5.346375) (0.91200,5.244012) (0.91600,5.054675)
(0.92000,4.775804) (0.92400,4.409030) (0.92800,3.961393) (0.93200,3.446402) (0.93600,2.884670)
(0.94000,2.303693) (0.94400,1.736310) (0.94800,1.217392) (0.95200,0.778659) (0.95600,0.442226)
(0.96000,0.214624) (0.96400,0.084159) (0.96800,0.024486) (0.97200,0.004617) (0.97600,0.000449)
(0.98000,0.000015) (0.98400,0.000000) (0.98800,0.000000) (0.99200,0.000000) (0.99600,0.000000)
(1.00000,0.000000)
};
\draw[contrast] (.707107,0)--(.707107,-2.43604);
\draw[Navy,fill=Gold,line width=1.1pt] (.707107,-2.43604)circle (2.35pt);
\fill[Blue] (0,.735759) circle(2.15pt);
\draw[aux] (.004,.83)--(.12,3.8)node[right] {$\varphi''(0)=2/\e$};
\node[anchor=east] at (.635,-2.46) {$-18/\e^2$};
\node[anchor=south] at (.707107,.02) {$1/\sqrt2$};
\node[below] at (1,0) {$1$};
\end{tikzpicture}\CFfigureend
\captionof{figure}{\textbf{The perturbation.} The marked values of the even function $\varphi''$ give the two exact concavity obstructions. The curve is sampled at intervals of \(0.004\). The two signs persist for every $0<\varepsilon\le1/100$.}\label{bumpfig}
\end{mpffigure}

The signs follow from the exact values, independently of the sampled curve. The ratio estimate therefore applies even to the ellipsoids of \fx{ellipsoid}. \done
\vfill\trail{\jump{appd}{Verification of (M4)}\hfill\jump{rational}{A second test for the same speed}}

\clearpage
\CFwhere{8.4\enspace / \enspace Examples · The earlier slope condition}
\subsection{A rational test for the same family}\label{rational}

For the entire range $0<\varepsilon\le1/100$ the speed \eqref{famtest} also admits the test
\begin{equation}\label{rat}
 \wrat(a,b)=\frac{(b^2-a^2)^2}{4a^3b^3}.
\end{equation}
This is the modified test of Section~\ref{firstbases} for the unperturbed harmonic base. We keep it fixed as the speed varies. We prove directly that it satisfies the older definition \cite[Definition~8.2]{Diss} and bounds $b/a$ without a further change of test.

\lead{Derivative signs and the fifth condition}
The test is symmetric, has degree $-2$ and satisfies (M1). For $x>0$ its logarithmic slope $\eta$ in \eqref{slopes} is
\[
 \etarat :=\frac{b\,\partial_b\wrat}{2\wrat}
   =\frac{1+3r^2}{2(1-r^2)}=\coth x-\frac12>0,\qquad
 \etarat '=-\etarat (1+\etarat)+\frac34 .
\]
Euler's identity gives $a\,\partial_a\wrat=-2(1+\etarat)\wrat<0$. Thus (M2)--(M3) hold. At $(a,b)=(r,1)$,
\[
 \alpha=\frac{1+\etarat}{r\etarat}=\frac3r-\frac{8r}{1+3r^2},\qquad
 \partial_a\alpha=-\frac3{r^2}-\frac{8(1-3r^2)}{(1+3r^2)^2}.
\]
The remainders after the leading terms are $O(r)$ and $O(1)$, respectively, both $o(r^{-1})$. Thus $\wrat$ satisfies the first expanding alternative of \cite[Definition~8.2(5), p.~31]{Diss}. In full, this alternative requires a constant $c_1>0$ with
\begin{equation}\label{oldbranch}
 \alpha(r,1)=\frac{c_1}{r}+o(r^{-1}),\qquad
 \partial_a\alpha(r,1)=-\frac{c_1}{r^2}+o(r^{-1})\qquad(r\downarrow0).
\end{equation}
Here $c_1=3$. The second alternative requires a nonzero leading term of order $r^{-2}$ in $\alpha$. The derivative remainder in \eqref{oldbranch} distinguishes the last two rows of Table~\ref{three}. Appendix~\ref{ratcheck} verifies the signs and Appendix~\ref{asymptotic} proves the entry for $\widehat w$.

\begin{center}
\captionof{table}{\textbf{Three tests for the same speed.} Asymptotics as $r=a/b\downarrow0$ for \eqref{famtest}. Each slope and quotient is computed with the test in its own row.}\label{three}
\small\renewcommand{\arraystretch}{1.35}
\setlength{\tabcolsep}{3pt}\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcccc@{}}
\toprule
Test & Degree & Slope $\alpha(r,1)$ & Quotient & Condition (5)\\
\midrule
$w$ in \eqref{famtest} & $-1$ & $r^{-3/2}$ & $\to1$ & Fails\\
$\widehat w$ from \eqref{change} & $-1$ & $\sim 5/r$ & $\sim 1/(4\sqrt r)$ & Fails\\
$\wrat$ in \eqref{rat} & $-2$ & $\sim 3/r$ & $\sim 1/(4r)$ & Holds\\
\bottomrule
\end{tabular*}
\end{center}

The rational test in the last row agrees with the modification of the \emph{harmonic} example. The middle row modifies the different, degree-\(-1\) test of \eqref{famtest}. Those operations give distinct functions even outside the bump.

\clearpage
\CFwhere{8.4\enspace / \enspace Examples · The direct bound}
\phantomsection\label{ratiopage}

\begin{CFcorollary}{\hyperref[cf:proof:20]{Explicit pinching from the rational test}}\label{ratbound}\label{cf:item:20}
\CFhyp{Here $a\le b$ are the curvatures, $m_0$ is the initial minimum speed magnitude and $\wrat$ is the rational test above. For \(F\) as in \eqref{famtest}, set \(K_0=(\max_{M_0}\wrat)/m_0\).}
\CFcon Throughout the smooth solution,
\[
                 \frac ba\le\big(\sqrt{1+K_0}+\sqrt{K_0}\big)^2.
\]
\end{CFcorollary}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:20}
\CFproofhead{cf:item:20}{Corollary~\ref*{cf:item:20}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:examples:305}

Now $p=d=2$. Since $\varphi\ge0$, with $k=b/a$ we have
\begin{equation}\label{direct}
 \Ur=\wrat f_\varepsilon^2
   =\frac{(k-1)^2}{4k}\exp(2\varepsilon^2\varphi(x/\varepsilon))
   \ge\frac{(k-1)^2}{4k}.
\end{equation}

The rational test satisfies (M4) by Appendix~\ref{ratcheck}. Hence \eqref{U} gives \(\Ur\le K_0\), or \((\sqrt{k}-1/\sqrt{k})^2\le4K_0\). Set \(\ell=\sqrt{k}\ge1\) here. Taking the nonnegative square root and multiplying by \(\ell\) gives
\[
 \ell^2-2\sqrt{K_0}\,\ell-1\le0,\qquad
 (\ell-\sqrt{K_0})^2\le1+K_0 .
\]
Thus \(\ell\le\sqrt{K_0}+\sqrt{1+K_0}\). This proves the bound, finite for every ellipsoid in \fx{ellipsoid}. \done
\lead{What separates the two unbounded quotients}
Both of the last two rows of Table~\ref{three} give pinching. To check the older condition one must also differentiate the level slope. The modified degree-\(-1\) test has leading slope \(5/r\), but after subtracting the leading derivative \(-5/r^2\) a term \(6r^{-3/2}\) remains. This exceeds the permitted \(o(r^{-1})\) error. Appendix~\ref{asymptotic} derives this term.
\scopebox{Scope of the comparison}{Dropping the fifth condition enlarges the class of tests. All three rows concern the same speed. In particular that speed also has a test meeting the earlier condition.}
\vfill\trail{\jump{three}{Three tests}\hfill\jump{ratcheck}{Sign checks}\hfill\jump{asymptotic}{Derivative expansion}}

\clearpage
\CFwhere{9.1\enspace / \enspace Regularity · A twice differentiable speed}
\section{An obstruction to smooth existence}\label{obstruction}
\deck{The algebraic conditions on a test do not supply missing regularity of the speed.}

\begin{CFproposition}{\hyperref[cf:proof:21]{A smooth ellipsoid with no smooth evolution}}\label{counter}\label{cf:item:21}
\CFhyp{Allow twice continuously differentiable symmetric elliptic speeds in place of the smooth speeds in \CFuse{thm}{Theorem A}.}
\CFcon Definition~7.2 of \cite{Diss} allows $C^2$ speeds. We construct one with $F_a,F_b>0$ that admits $\wrat$ under all five conditions of \cite[Definition~8.2]{Diss}. Yet a smooth ellipsoid has no smooth short-time evolution under this speed. This holds even if one requires joint smoothness only for positive times and $C^3$ convergence of the embeddings to the initial one.
\end{CFproposition}
\subsection{A twice differentiable speed with an admissible test}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:21}
\CFproofhead{cf:item:21}{Proposition~\ref*{cf:item:21}}
The smoothness hypothesis in \CFuse{thm}{Theorem A} matters even with an admissible test. Force the curvature ratio through a loss of differentiability.
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:regularity-limit:9}
\CFstep{1}{Construct the speed}
The estimates in \CFuse{ratcheck}{Appendix D} require two derivatives. They allow us to retain the MPF inequalities while changing the higher regularity.
Fix $\varepsilon=1/100$. Choose an even $C^\infty$ cutoff $0\le\zeta\le1$ supported in $1/4<|z|<3/4$ and equal to one near $|z|=1/2$. Let $g(z)=\zeta(z)\big||z|-1/2\big|^3$ and put
\[
 \psi=\frac{g}{1+\|g'\|_\infty+\|g''\|_\infty}.
\]
Near either $z_0=\pm1/2$, $\psi$ is a positive multiple of $|z-z_0|^3$, so the one-sided limits of its third derivative differ. Near zero it vanishes. Hence $\psi$ is even and $C^2$ but not $C^3$, with $\|\psi'\|_\infty,\|\psi''\|_\infty\le1$. For signed $x=\log(b/a)$ define
\begin{equation}\label{rough}
 f_\psi(a,b)=\frac{ab}{a+b}\exp\!\big(\varepsilon^2\psi(x/\varepsilon)\big),\qquad
 F_\psi=-f_\psi^{-2}.
\end{equation}
This speed is symmetric, $C^2$ and homogeneous of degree $-2$. Its base has logarithmic slope
\[
 q=q_0+\varepsilon\psi'(x/\varepsilon),\qquad
 q'=-q_0(1-q_0)+\psi''(x/\varepsilon),\qquad q_0=\frac1{1+\e^x}.
\]
For $0\le x<\varepsilon$ we have $1/3<q_0\le1/2$, so $0<q<1$ and $|q'|\le5/4$. For $x\ge\varepsilon$ we have $q=q_0$. Since $b\,\partial_b F_\psi=-2qF_\psi$ and $a\,\partial_a F_\psi=-2(1-q)F_\psi$, symmetry gives strict ellipticity throughout the cone. The calculations \eqref{ratout} and \eqref{ratin} in Appendix~\ref{ratcheck} apply. The former uses only $q=q_0$ outside and the latter only $0<q<1$, $|q'|\le167$ inside. The remaining conditions concern $\wrat$ alone and the sign of the degree. This verification uses at most two derivatives of the speed. It is independent of any existence assertion.

\clearpage
\CFwhere{9.2\enspace / \enspace Regularity · A transverse crossing}
\subsection{An ellipsoid crossing the singular ratio}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:regularity-limit:30}
\CFstep{2}{Force a transverse crossing}
The meridian of the ellipsoid lets us test the speed along a curve that crosses its loss of smoothness transversely.
Take $L=2$ and $X_0(\vartheta,\phi)=(L\cos\vartheta,\sin\vartheta\cos\phi,\sin\vartheta\sin\phi)$. Write $S=L^2\sin^2\vartheta+\cos^2\vartheta$. The outer normal is $(\cos\vartheta,L\sin\vartheta\cos\phi,L\sin\vartheta\sin\phi)/\sqrt S$. Differentiation gives diagonal first and second fundamental forms with entries $(S,\sin^2\vartheta)$ and $(L/\sqrt S,L\sin^2\vartheta/\sqrt S)$. Consequently
\begin{equation}\label{ellratio}
 a=\frac L{S^{3/2}},\qquad b=\frac L{\sqrt S},\qquad
 x=\log S,\qquad \frac{\dd x}{\dd\vartheta}=\frac{2(L^2-1)\sin\vartheta\cos\vartheta}{S}>0
\end{equation}
on $0<\vartheta<\pi/2$. Hence $x$ crosses $\varepsilon/2$ transversely between $0$ and $\log4$. The principal curvatures are distinct there. Were $-F_\psi$ smooth along the meridian, then
\[
 \psi(x/\varepsilon)=-\frac1{2\varepsilon^2}
  \log\!\left[(-F_\psi)\left(\frac{ab}{a+b}\right)^2\right]
\]
would be smooth in the local coordinate $x/\varepsilon$, a contradiction. In particular a flow smooth up to time zero cannot have this normal velocity. Figure~\ref{crossing} shows how the velocity loses its third derivative.
\clearpage\CFwhere{9.2\enspace / \enspace Regularity · Positive times}
\begin{mpffigure}
\CFfigurealt{Near the crossing z equals one half, the perturbation is a multiple of the absolute cube of the displacement. Its scaled third derivative jumps from minus six to plus six, with both endpoint values excluded.}%
\begin{tikzpicture}[mpf,x=1mm,y=1mm]
\begin{scope}
\draw[axis] (-26,0)--(26,0) node[right]{\(u\)};
\draw[axis] (0,-2)--(0,29);
\draw[maincurve] plot[domain=-1:1,samples=81] ({22*\x},{20*abs(\x)^3});
\node[anchor=west] at (1,22){\(\lvert u\rvert^3\)};
\draw[Navy,fill=Gold] (0,0) circle(1.7pt);
\node[below] at (0,-1){\(0\)};
\end{scope}
\begin{scope}[xshift=73mm,yshift=11mm]
\draw[axis] (-26,0)--(26,0) node[right]{\(u\)};
\draw[axis] (0,-13)--(0,18);
\draw[maincurve] (-22,-10)--(0,-10) (0,10)--(22,10);
\draw[Navy,fill=white,line width=.9pt] (0,-10) circle(2.2pt) (0,10) circle(2.2pt);
\node[anchor=east] at (-1,10) {\(+6\)};
\node[anchor=west] at (1,-10) {\(-6\)};
\node[above] at (13,10) {\(\dd^3/\dd u^3\)};
\end{scope}
\end{tikzpicture}\CFfigureend
\captionof{figure}{\textbf{Loss of the third derivative.} Write \(u=x/\varepsilon-1/2\) locally. After removing a positive constant factor, the profile is \(\lvert u\rvert^3\) (left). Its third derivative (right) has distinct one-sided limits at the crossing. Open circles exclude \(u=0\).}\label{crossing}
\end{mpffigure}

\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:regularity-limit:66}
\CFstep{3}{Persist at positive time}
The assumed \(C^3\) convergence preserves transversality for small positive times. Smooth normal velocity would then give the missing regularity along the curve.
Choose a closed meridian interval around the crossing on which $b-a$ and $\partial_\vartheta x$ have positive lower bounds and the endpoint values straddle $\varepsilon/2$. Under $C^3$ convergence of the embeddings the shape operators converge in $C^1$ there. Their ordered eigenvalues do too, by the spectral gap. The crossing therefore persists at every sufficiently small positive time. Joint smoothness would make $-F_\psi=\ip{\partial_tX}\nu$ smooth on each such slice, giving the same contradiction.\done
\begin{mainresult}{Answer to the question in the dissertation}
For a smooth symmetric homogeneous speed of nonzero degree with \(F_a,F_b>0\), one MPF suffices for smooth round convergence of every smooth closed strictly convex initial surface in \(\R^3\), after the centering and scaling of Theorem~\ref{thm}. The four conditions control the shape in both directions. Proposition~\ref{counter} shows why admissibility of a test alone cannot supply smooth existence at the earlier \(C^2\) regularity. For the expanding ellipsoid on page~\pageref{overview}, the modified test bounds \(b/a\) using its own initial maximum, even when the estimate on \(U\) gives no information.
\end{mainresult}
\vfill\trail{\jump{thm}{Theorem A}\hfill\jump{mpf}{The criterion}\hfill\jump{ratcheck}{Rational test}}

\clearpage
\CFwhere{Credits\enspace / \enspace Contributions and disclosure}
\phantomsection\label{credits}

\section*{Author contributions}
\addcontentsline{toc}{section}{Author contributions}
Martin Franzen posed the question about round convergence in his doctoral dissertation \cite[\S1.4.2, p.~xii]{Diss} and initiated the present investigation. He is the sole author of this manuscript.

\subhead{Acknowledgments}
The search for monotone curvature quantities builds on the work of Ben Andrews \cite{AGau} and Oliver C.\ Schn\"urer \cite{Sn1,Sn2}. The examples of Felix Schulze and Oliver C.\ Schn\"urer \cite{Sz2} also motivated the earlier formulation of the MPF conditions \cite[Definition~8.2]{Diss}.

The proof uses K.\ Tso's quotient method \cite{T}, the reflection principle of Bennett Chow and Robert Gulliver \cite{CG}, and Ben Andrews' regularity estimate in two space variables \cite{APar}. The alternative proof in Appendix~\ref{altproof} draws on results of Ben Andrews and James McCoy \cite{AM,ASurf}. The citations at each step specify how these results enter the argument.

\bigskip
\CFai\label{ai}

\scopebox{Review status}{This preprint was prepared with extensive AI assistance. Computational checks cover selected identities and inequalities. Independent human review is pending.}

\subhead{Calculation checks}
The source archive includes \texttt{anc/check\_identities.py}. It checks the gradient coefficients, the change of test and polynomial bounds in Appendix~D with exact rational arithmetic. The plotted samples in Figure~\ref{bumpfig} illustrate signs established analytically.
\vfill\trail{\jump{appa}{Appendices}\hfill\jump{glossary}{Glossary}\hfill\jump{index}{Notation}\hfill\jump{refs}{References}}

\clearpage
\CFwhere{A.1\enspace / \enspace Regularity · Local coordinates}

\appendix
\section{Interior estimates in a planar chart}\label{appa}
We prove Lemma~\ref{interior}. The bounds in \eqref{reg} control \(h\), its first derivatives and the radius tensor. We use planar coordinates only in this appendix. In particular \(x\) is a point in a disk and \(u\) is a homogeneous extension.
\subsection{The operator in coordinates}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:6}
\CFproofhead{cf:item:6}{Lemma~\ref*{cf:item:6}}
The convergence proofs need all derivatives from two-sided radius bounds. In two spatial dimensions a local chart removes the need for global concavity.
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:appendices:7}
\CFstep{1}{Uniform parabolicity}
In a chart the eigenvalue bounds in \eqref{reg} control the coefficients of the linearization. This is where the two-sided radius estimate enters.
On a planar disk let $\ell=\abs{(x,1)}$, $\nu=(x,1)/\ell$, $P_xv=\operatorname{proj}_{\nu^\perp}(v,0)$ and $u(x,t)=\ell h(\nu,t)$. The differential of the homogeneous extension of $h$ is $h\nu+\nb h$. Since $\dd\nu=P_x/\ell$, we get
\[\begin{gathered}
 D^2u=\ell^{-1}P_x^*\rr[h]P_x,\quad
 u_t=\mathcal H(D^2u,x)+\beta u,
 \\ \mathcal H(J,x)=-\gamma\ell^{1-\sigma}F(P_x J^{-1}P_x^*).
\end{gathered}\]
The singular values of $P_x$ are $1/\ell,1$, so $r_-\ell^{-3}I\le J\le r_+I$. On a slightly larger compact positive matrix interval times the closed disk, denoted by $\mathcal K$, $\mathcal H$ is smooth with $0<\lambda_0 I\le\mathcal H_J\le\Lambda_0 I$.

Indeed, for \(J=D^2u\), inversion gives \(\rr[h]^{-1}=\ell^{-1}P_x J^{-1}P_x^*\). Multiplying \(h_t\) by \(\ell\) and using the homogeneity of \(F\) yields the factor \(\ell^{1-\sigma}\) above. The matrix derivative in the direction \(N\ge0\) is
\[
  \gamma\ell^{1-\sigma}\dot F_{P_xJ^{-1}P_x^*}
        [P_xJ^{-1}N J^{-1}P_x^*].
\]
The two minus signs cancel. Compactness makes the strict ellipticity quantitative.
\lead{Why the interior estimate applies}
For $C=\sup_{\mathcal K}\abs{\mathcal H_x}$ and $\mathcal P(Z)=\sup_{\lambda_0 I\le A\le\Lambda_0 I}\tr(AZ)$ extend the operator by
\[
 \mathcal H_{\rm ext}(J,x)
  =\inf_{(K,y)\in\mathcal K}
  \big\{\mathcal H(K,y)+\mathcal P(J-K)+C\abs{x-y}\big\}.
\]
Integration along segments in $\mathcal K$ proves agreement there, taking $(K,y)=(J,x)$ for the reverse inequality. Each candidate is uniformly Lipschitz, with increments between $\lambda_0\tr N$ and $\Lambda_0\tr N$ under $J\mapsto J+N$ for $N\ge0$. Both properties pass to the infimum.

The term \(\beta u\) is globally Lipschitz in \(u\) and leaves the matrix bounds unchanged. Along the solution the extension agrees with the smooth local operator.
\vfill\trail{\jump{boot}{H\"older bounds and bootstrap}\hfill\jump{interior}{Lemma \ref*{interior}}}

\clearpage
\CFwhere{A.2\enspace / \enspace Regularity · Higher derivatives}

\subsection{From second derivatives to smooth compactness}\label{boot}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:appendices:37}
\CFstep{2}{Bootstrap}
Once the second derivatives are Hölder continuous, the differentiated equation has Hölder coefficients. We can now increase the spatial order one derivative at a time.
The extended operator is Lipschitz in all arguments and uniformly elliptic. The estimates below apply on smaller disks and after a fixed positive time, with constants uniform over the chosen chart.
By \eqref{reg}, $Du,D^2u,u_t$ are bounded. Hence \cite[Theorem~5 and \S\S3.3--3.4]{APar} gives a spatial H\"older exponent $\zeta\in(0,1)$ for $D^2u$ and time exponent $(1+\zeta)/2$ for $Du$. On a smaller disk, spatial difference quotients of $Du$ with step $h_0$ give
\[
 |D^2u(x,t)-D^2u(x,t')|\le C\big(h_0^\zeta+|t-t'|^{(1+\zeta)/2}/h_0\big).
\]

For example, approximate \(\partial_i\partial_j u\) at each time by the forward difference of \(\partial_j u\) in direction \(i\). Each approximation costs at most \(Ch_0^\zeta\) by the spatial estimate, and the difference between the two approximations costs at most \(2C|t-t'|^{(1+\zeta)/2}/h_0\).
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:appendices:45}
\CFstep{3}{Time regularity}
To obtain compactness in space and time, express time derivatives through the equation and the spatial derivatives just bounded.
Choose $h_0=|t-t'|^{1/2}$ for nearby times. The equation gives parabolic H\"older bounds for $u_t$ as well. For the original smooth operator, $v=\partial_i u$ satisfies
\[
 v_t=\mathcal H_J^{kl}(D^2u,x)\,\partial_k\partial_l v
       +\beta v+\mathcal H_{x_i}(D^2u,x).
\]
All coefficients and the source are H\"older controlled. Interior Schauder estimates \cite[Theorem~7.2]{AM} and induction on nested cylinders give all the claimed bounds. Finitely many rotations cover $\Sp$.

At the first step, \(v\) gains two spatial derivatives with H\"older bounds, so \(u\) has three. After each further differentiation the highest derivatives again occur in the same linear principal part. All lower terms involve estimates already obtained. For any fixed derivative order, choose the finitely many intermediate cylinders inside the original one with the last cylinder still covering the desired smaller disk and time range. This proves Lemma~\ref{interior}. \done
\lead{Application to the two signs}
The normalized supports on late time intervals satisfy \eqref{reg} with \(\gamma=c^{-1}\). The zeroth-order coefficient is \(+1\) for contraction and \(-1\) for expansion. Before rescaling the coefficients are \(\gamma=1\) and \(\beta=0\).
\vfill\back{interior}{the interior estimate}
\trail{\jump{endc}{Contracting limit}\hfill\jump{ende}{Expanding limit}}

\clearpage
\CFwhere{B.1\enspace / \enspace Contraction · Meridian integrals}

\section{Width and spherical approximation}\label{appb}
\subsection{Two integrations along a meridian}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:10}
\CFproofhead{cf:item:10}{Lemma~\ref*{cf:item:10}}
Width first detects collapse and then controls the error of a sphere. One meridian identity serves both purposes.
\CFplan{The same meridian formula gives two estimates. Read either integration first.}{%
1 & the support tensor \eqref{support} & \hyperref[cf:step:appendices:63]{Meridian formula}\\
2 & Step 1 and pinching & \hyperref[cf:step:appendices:71]{Width}\\
3 & Step 1 and projection off the first harmonics & \hyperref[cf:step:appendices:78]{Translation error}\\
}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:appendices:63}
\CFstep{1}{Meridian formula}
Restrict the support equation \eqref{support} to a great circle. Its homogeneous solutions represent translations.
We prove Lemma~\ref{widthlemma}. On this page \(u\) is the support restricted to a meridian and \(\zeta\) is a linear spherical harmonic. All spherical integrals use the round area element.
Use polar coordinates $(\theta,\phi)$ about $e$, and write $E=\partial_\theta$. On each meridian put $u(\theta)=s(\theta,\phi)$. Since meridians are geodesics, $\rr[s](E,E)=u''+u$. For any smooth weight $k$,
\[
 \int_0^\pi (u''+u)k\,\dd\theta
 =[u'k-uk']_0^\pi+\int_0^\pi u(k''+k)\,\dd\theta .
\]

\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:appendices:71}
\CFstep{2}{Width}
The pinching estimate transfers control from a single meridian to transverse directions.
With $k=\sin\theta$, integrate in $\phi$ and use $\ell_1\le\Pi\ell_2$ to obtain
\[
 2\pi(s(e)+s(-e))=\int_{\Sp}\rr[s](E,E)
 \ge\frac1{1+\Pi}\int_{\Sp}(\Lb s+2s)=\frac{8\pi\bar s}{1+\Pi}.
\]
A diameter segment of length $\mathsf{d}$ and direction $v$ gives $s(\nu)+s(-\nu)\ge \mathsf{d}\abs{\ip v\nu}$. Averaging yields $2\bar s\ge \mathsf{d}/2$, proving the first bound of \eqref{int}.
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:appendices:78}
\CFstep{3}{Translation error}
Projecting away the first harmonics leaves an error controlled by the radius gap in \eqref{int}.
With $k=\sin\theta(1+\cos\theta)$, we have $k'(0)=2$, $k'(\pi)=0$ and $k''+k=-3\sin\theta\cos\theta$. Write $\zeta=\ip\nu e$. The same integration as above, and $\Lb\zeta=-2\zeta$ for the second identity, give
\[
 \int_{\Sp}(1+\zeta)\rr[s](E,E)=4\pi(s(e)-\ip ze),\qquad
 \frac12\int_{\Sp}(1+\zeta)\tr\rr[s]=4\pi\bar s.
\]

For the first identity the boundary term contributes \(2s(e)\) on each meridian, and the integral term is \(-3\int_{\Sp}s\zeta=-4\pi\ip ze\) after integration in \(\phi\). For the second, self-adjointness of \(\Lb\) gives
\[
 \tfrac12\int_{\Sp}(1+\zeta)(\Lb s+2s)
 =\tfrac12\int_{\Sp}s[-2\zeta+2(1+\zeta)]=4\pi\bar s.
\]
Subtract and use $\abs{\rr[s](E,E)-\tfrac12\tr\rr[s]}\le(\ell_1-\ell_2)/2$ and $1+\zeta\le2$. Maximizing over $e$ proves the second bound.
\done
\vfill\back{widthlemma}{the width estimate}
\trail{\jump{finishc}{Applying the error estimate}}

\CFturn
\CFwhere{B.2\enspace / \enspace Contraction · Alternative argument}

\subsection{An alternative proof after collapse}\label{altproof}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:altproof}

\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:appendices:98}
After collapse it suffices to reach the pinching range once. The estimate for the maximum ratio determines when this happens.
The direct proof in Section~\ref{finishc} estimates both the center and the radius. Here we record the precise point at which the earlier literature suffices. We start with the two pinching estimates and the collapse proved in Section~\ref{collapse}.
Once \eqref{pin} and point collapse have been proved, one can also finish part~\textup{(a)} without the second inequality of \eqref{int}. Indeed the circumradius tends to zero, and $B_\varepsilon$ in \eqref{pin} is independent of time for each $\varepsilon>0$. Thus \cite[Theorem~3.1]{AM} gives convergence of the circumradius divided by the inradius to one. These radii can have different centers.

By \cite[Proposition~12.1]{AM} we then have $\min F\ge C^{-1}(T-t)^{-\sigma/(1+\sigma)}$. To match their Conditions~4.1 one may replace $F$ by $2^\sigma F/c$ and rescale time. For their cone restriction, put $H=a+b$ and let $A^\circ$ denote the trace-free second fundamental form. Choose
\[
 \frac{(\Pi-1)^2}{2(\Pi+1)^2}<\delta_0<\frac12 .
\]
Then $\abs{A^\circ}^2/H^2=(b-a)^2/(2H^2)<\delta_0$ throughout the flow, and the closure of this cone on $H=1$ lies in the positive quadrant. The speed derivatives there are bounded.

By \eqref{compare}, $\min a\to\infty$, hence $\max(b/a)\to1$ by \eqref{pin}. Restarting on a late slice $t_*$ with $\max(b/a)<1+2/(\sigma-1)$, we may apply Andrews \cite[Theorem~3]{ASurf} to $F/c$ in time $c(t-t_*)$. Uniqueness identifies the solution and the normalization is exactly $R(t)$. Only the restarted flow needs the threshold in that theorem.

\lead{Matching the scale}
In the new time \(t'=c(t-t_*)\) the speed is \(F/c\), of value one at \((1,1)\). The remaining time in that variable is \(c(T-t)\). Therefore the normalizing radius in the restarted problem is
\[
 [(1+\sigma)c(T-t)]^{1/(1+\sigma)}=R(t).
\]
The threshold is available because \(1+2/(\sigma-1)>1\) and the maximum ratio tends to one. This argument imposes no smallness condition on the data at time zero. \done
\vfill\back{endc}{the conclusion of part (a)}

\clearpage
\CFwhere{C.1\enspace / \enspace Expansion · Logarithmic slopes}

\section{Changing the expanding test}\label{appc}
\subsection{From the two Hessians to the slope bounds}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:12}
\CFproofhead{cf:item:12}{Lemma~\ref*{cf:item:12}}
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:appendices:122}
Euler's identity turns \eqref{coeff} into the two scalar inequalities \eqref{E} and \eqref{G}. The identities are also checked in \CFprog{1}.
We prove Lemma~\ref{derivlemma}. Use \(p=-\sigma\), \(d=-\chi\), \(\mu=1-q\) and \(D=\eta+q\) as in Section~\ref{log}. The prime differentiates in \(x=\log(b/a)\). The subscript \(z\) below instead differentiates along the straight tangent.
Euler's identity gives $\alpha=b(1+\eta)/(a\eta)$. Along the straight line $(a,b)+za(1,\alpha)$, the change in $x$ is
$\log(1+(1+1/\eta)z)-\log(1+z)$, with the original $\eta$ fixed. Hence
\[
 x_z(0)=1/\eta,\qquad x_{zz}(0)=-2/\eta-1/\eta^2.
\]
Write $\log w=\chi\log a+\omega(x)$ and $\log V=\sigma\log a+\omega_V(x)$, so $\omega'=-\chi\eta$ and $\omega_V'=\sigma q$. At $z=0$ the first derivatives along the line are $0$ and $\sigma D/\eta$, respectively. Differentiating a second time gives
\[
 \begin{aligned}
 a^2D_\alpha^2 w&=\frac{\chi w}{\eta^2}\big[\eta(1+\eta)-\eta'\big],\\
 a^2D_\alpha^2 F&=\frac{\sigma F}{\eta^2}\big[(\sigma-1)D^2+q'-q\mu\big],\\
 B_\times&=\frac{\sigma\chi Fw D}{ab(b-a)}.
 \end{aligned}
\]

Here we use \(a^2D_\alpha^2 V/V=(\log V)_{zz}+((\log V)_z)^2\) and \(F=-V\). For \(w\) the squared first derivative vanishes. For the last identity substitute the four Euler expressions for \(F_a,F_b,w_a,w_b\) in \(B_\times\).
To see exactly how the signs enter, denote the two square brackets by $J_w,J_F$. Substitute in \eqref{coeff} and use $2b/(b-a)=Q+1$ and $2a/(b-a)=Q-1$ to find
\begin{align*}
 \frac{a^3\eta^2 E_w}{\sigma\chi Fw}
  &=(1+\eta)J_F-\mu J_w+(Q+1)(1+\eta)^2D\\
  &=(1+\eta)q'+\mu\eta'+(1+\eta)D\big[Q(1+\eta)-pD\big]=:\Ee,\\
 -\frac{a^2 b\eta^2\alpha^2 G_w}{\sigma\chi Fw}
  &=\eta J_F+qJ_w-(Q-1)\eta^2D\\
  &=\eta q'-q\eta'-\eta D(pD+Q\eta)=:\Gg .
\end{align*}
Since $\sigma\chi Fw<0$, the required signs are $\Ee\ge0$ and $\Gg\le0$. The derivative terms in these expressions are $\mu D'-D\mu'$ and $Dq'-qD'$, respectively. Dividing by $\mu D$ and $qD$ gives \eqref{E} and \eqref{G}.
\done
\vfill\back{derivlemma}{the gradient inequalities}

\clearpage
\CFwhere{C.2\enspace / \enspace Expansion · Regularity of the new test}

\subsection{Extension across equal curvatures}\label{umbilic}
The change of test uses \(k=p/d>0\). Derivatives of \(w^k\) alone can be singular at zero. We estimate the difference between the two tests instead, working near a fixed point of the diagonal \(a=b>0\).
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:umbilic}

\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:appendices:157}
Symmetry gives a second-order zero on the diagonal. The issue is how much of that vanishing survives two differentiations.
For completeness, $\widehat w$ in \eqref{change} is actually $C^2$ even when $k=p/d$ is not integral. Locally near the diagonal, $w\ge0$ and $w\in C^2$ imply $\abs{\nabla w}^2\le Cw$ in curvature coordinates. Indeed, take a local Hessian bound $K>0$ and apply Taylor's inequality at the step $-\nabla w/K$, which stays in the chart near the diagonal since $\nabla w=0$ there. This gives $\abs{\nabla w}^2\le2Kw$.

\lead{Orders of vanishing}
Consider \(w^k/V\), where \(V=-F\). Locally \(1/V\) has bounded derivatives through order two. Off the diagonal,
\[
 \nabla(w^k)=k w^{k-1}\nabla w,\qquad
 \nabla^2(w^k)=k w^{k-1}\nabla^2 w
       +k(k-1)w^{k-2}\nabla w\otimes\nabla w.
\]
By the preceding bound the second term on the right is \(O(w^{k-1})\), just like the first.
Write $\widehat w-w=w\,H(w^k/V)$ with $H(t)=(1-\lambda t)^{-1/k}-1$ smooth near zero and $H(0)=0$. Since $V$ is smooth and positive, the first two derivatives of $w^k/V$ off the diagonal are $O(w^{k-1/2})$ and $O(w^{k-1})$. The corresponding derivatives of $\widehat w-w$ are $O(w^{k+1/2})$ and $O(w^k)$. As $w=O((a-b)^2)$, the difference and its gradient extend differentiably by zero, and its Hessian tends to zero.

Explicitly, for \(\Delta_w=\widehat w-w\) these estimates read
\[
 \Delta_w=O(|a-b|^{2+2k}),\quad
 \nabla\Delta_w=O(|a-b|^{1+2k}),\quad
 \nabla^2\Delta_w=O(|a-b|^{2k}).
\]
The first two exponents exceed one, and the third is positive. This proves the claimed \(C^2\) extension at every positive diagonal point. \done
\vfill\back{changeproof}{pinching with the modified test}

\clearpage
\CFwhere{D.1\enspace / \enspace Examples · The perturbed base}

\section{Tests for the perturbed harmonic base}\label{appd}
\subsection{The degree-minus-one test}\label{bumpcheck}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:bumpcheck}

\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:appendices:184}
Outside the support of the perturbation the old signs suffice. On its support we need uniform margins for the test of degree minus one.
We verify Proposition~\ref{familyclaim} for \(0<\varepsilon\le1/100\), \(p=2\), \(d=1\), using \(\Ee,\Gg\) from Section~\ref{log}.
By symmetry it suffices to check $x>0$ and ellipticity at $x=0$. Put
\[
 y=\eta=\frac1{\e^{x/2}-1},\quad N=1+2y+2y^2,\quad
 q_0=\frac{r}{1+r}=\frac{y^2}{N},\quad Q=\frac{N}{1+2y}.
\]
Indeed $bw_b/w=\sqrt r/(1-\sqrt r)$ and $r=y^2/(1+y)^2$. Thus $y'=-y(1+y)/2$, $q_0'=-q_0(1-q_0)$ and $q=q_0+\varepsilon\varphi'(x/\varepsilon)$. Since $y>1/(\e^x-1)$, the reaction inequality $3y+2q\ge(Q-1)/2$ follows once $0<q<1$.

\lead{Outside the perturbation}
For $x\ge\varepsilon$, $q=q_0\in(0,1)$. Now $D=y(1+y)(1+2y)/N$. Using $1-q_0=(1+y)^2/N$, the first expression in Section~\ref{log} becomes
\[
 \begin{aligned}
 \frac{2N^2\Ee}{y(1+y)^3}&=-2y-N+2N^2-4y(1+2y)^2\\
 &=1-2y^2+8y^4=(1-y^2)^2+7y^4>0.
 \end{aligned}
\]
Also $\Gg/y=-q_0(1-q_0)+q_0(1+y)/2-D(2D+Qy)<0$, because $q_0(1+y)\le y^2$ and $D>y$.

\lead{Inside the perturbation}
Write $z=x/\varepsilon$ and $t_z=(1-z^2)^{-1}$ for $0\le z<1$. Then
\[
 \varphi'=\e^{-t_z}(2z-2z^3t_z^2),\qquad
 \varphi''=\e^{-t_z}(2-10z^2 t_z^2-8z^4t_z^3+4z^4t_z^4).
\]
Using $t^j\e^{-t}\le j!$ for $t\ge0$ gives $\abs{\varphi'}\le6$, $\abs{\varphi''}\le166$. Since $q_0=1/(1+\e^x)$, here $1/3<q_0\le1/2$, so $0<q<1$ and $\abs{q'}\le167$. Indeed $bF_b=-2Fq$ and $aF_a=-2F(1-q)$, so both partial derivatives are positive throughout the cone. For $0<x<\varepsilon$ we have $y\ge2/x-1\ge199$ since $\e^u\le(1-u)^{-1}$ for $0\le u<1$. Now $Q\ge y$, $y<D<y+1$ and $Q(1+y)-2D\ge(1+y)(y-2)$. Inserting these bounds and $y^{\prime}=-y(1+y)/2$ gives
\[
 \begin{gathered}\frac{\Ee}{1+y}\ge -167-\tfrac y2+y(1+y)(y-2)>0,\\
 \frac{\Gg}{y}\le167+\tfrac{1+y}{2}-y^3<0.\end{gathered}
\]
Thus (M4) holds. Theorem~\ref{thm} gives smooth round convergence for every smooth closed strictly convex initial surface under $F=-f_\varepsilon^{-2}$.
\done
\vfill\back{familyclaim}{the perturbed family}

\clearpage
\CFwhere{D.2\enspace / \enspace Examples · The rational test}

\subsection{The rational test on the full quadrant}\label{ratcheck}
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:ratcheck}
This second test is also used in the limited-regularity example. The signs can be checked separately on and off the perturbation.
\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:appendices:221}
For the rational test we can clear the denominators first and estimate the perturbation in the resulting expressions.
For \(\wrat\) use the logarithmic slope \(\etarat=\coth x-1/2\) from Section~\ref{rational}. Thus \(D=\etarat+q\) and \(\etarat'=-\etarat(1+\etarat)+3/4\). We verify (M4) with \(p=d=2\).
\lead{Outside the perturbation}
For $x\ge\varepsilon$ we have $q=(Q-1)/(2Q)$, $\etarat =(Q^2-Q+1)/(2Q)$ and $D=\etarat +q=Q/2$. Substituting these identities and $Q'=-(Q^2-1)/2$ in Section~\ref{log} yields
\begin{equation}\label{ratout}
 \begin{aligned}
 3\etarat +2q-(Q-1)/2&=Q+1/(2Q),\\
 8Q\Ee&=Q^5-2Q^2+2Q+2,\\
 -8Q\Gg&=Q^5+2Q^2+2Q-2 .
 \end{aligned}
\end{equation}
All three expressions are positive. In ascending powers of $Q-1$ the last two have coefficients $(3,3,8,10,5,1)$ and $(3,11,12,10,5,1)$.

\lead{Inside the perturbation}
For $0<x<\varepsilon$, $\tanh x\le x$ implies $\etarat \ge1/x-1/2\ge99$. We have $Q\ge \etarat $, $\etarat <D<\etarat +1$ and $\etarat -(Q-1)/2=(1-r)/(2(1+r))>0$, proving the reaction inequality. Since $Q(1+\etarat)-2D\ge(1+\etarat)(\etarat -2)$, the bounds $0<q<1$ and $\abs{q'}\le167$ from Section~\ref{bumpcheck} give
\begin{equation}\label{ratin}
\begin{aligned}
 \frac{\Ee}{1+\etarat}&=q'+(1-q)\frac{\etarat '}{1+\etarat}+D[Q(1+\etarat)-2D]\\
 &\ge -167-\etarat +\etarat (1+\etarat)(\etarat -2)>0,\\
 -\frac{\Gg}{\etarat}&=-q'+q\frac{\etarat '}\etarat +D(2D+Q\etarat)\\
 &\ge -167-(1+\etarat)+\etarat ^3>0 .
\end{aligned}
\end{equation}
Both lower bounds are increasing and positive from $\etarat =99$ onwards. This proves (M4). For completeness, on approaching $(s,s)$ with $s>0$, $\alpha\to1$ and $D_\alpha^2\wrat\to0$. Indeed $\wrat=(b-a)^2(a+b)^2/(4a^3b^3)$, so $B_\times\to-2s^{-4}(F_a+F_b)(s,s)$. The two gradient coefficients in \eqref{coeff} therefore have nonpositive limits.
\done
\lead{Which estimates depend on the speed}
Only \(q=q_0\) outside and \(0<q<1\), \(|q'|\le167\) inside entered the argument. This is why the same calculation works for the \(C^2\) speed in Section~\ref{obstruction}.
\vfill\back{ratbound}{the direct bound}
\trail{\jump{counter}{Use in the regularity example}}

\clearpage
\CFwhere{D.3\enspace / \enspace Examples · The derivative remainder}

\subsection{The derivative of the modified level slope}\label{asymptotic}
We establish the middle row of Table~\ref{three}. The first expanding alternative in \eqref{oldbranch} restricts both the slope and the remainder after differentiating it.
\par\Needspace{5\baselineskip}\phantomsection\label{cf:proof:asymptotic}

\par\Needspace{4\baselineskip}\phantomsection\label{cf:step:appendices:255}
The old condition concerns the derivative as well as the slope. We therefore differentiate the exact remainder before taking the limit.
Apply \eqref{change} to $w$ in \eqref{famtest}, for which $\lambda=1$. Put $\varrho=\sqrt r$. Near $r=0$ the perturbation vanishes, and
\[\begin{gathered}
  \theta=1-U=\frac{4\varrho(1-\varrho+\varrho^2)}{(1+\varrho^2)^2},\\
  D=\frac{\varrho}{1-\varrho}+\frac{\varrho^2}{1+\varrho^2}=\frac{\varrho(1+\varrho)}{(1-\varrho)(1+\varrho^2)} .
\end{gathered}\]
Thus $\widehat U=U/\theta\sim1/(4\varrho)$, whereas $\Ur\sim1/(4\varrho^2)$ by \eqref{direct}. From \eqref{inc} we get
\[
 \widehat\eta=\frac{D}{\theta}-q
 =\frac{(1+\varrho)(1+\varrho^2)}{4(1-\varrho)(1-\varrho+\varrho^2)}-\frac{\varrho^2}{1+\varrho^2}
 =\frac14+\frac34\varrho+O(\varrho^2).
\]

For the linear term, the numerator of the first fraction is \(1+\varrho+O(\varrho^2)\). The denominator divided by four is \(1-2\varrho+O(\varrho^2)\). It follows that
\[
  1+1/\widehat\eta=1+4(1-3\varrho+O(\varrho^2))
       =5-12\varrho+O(\varrho^2).
\]
Since $\widehat\alpha=(1+1/\widehat\eta)/r$, it follows that
\begin{equation}\label{hatfailure}
 \widehat\alpha(r,1)=\frac5r-\frac{12}{\sqrt r}+O(1),\qquad
 \partial_a\widehat\alpha(r,1)=-\frac5{r^2}+\frac6{r^{3/2}}+O(r^{-1/2}).
\end{equation}
Indeed $1+1/\widehat\eta$ is analytic in $\varrho$ near zero. After division by $\varrho^2$ the bounded remainder is still analytic in $\varrho$, and $\partial_a$ at $b=1$ acts as $(2\varrho)^{-1}\dd/\dd \varrho$. Thus the first relation of \eqref{oldbranch} forces $c_1=5$, but the second fails because of $6r^{-3/2}$. The other alternative is excluded by the leading power. This completes Table~\ref{three}.
\done
\scopebox{The derivative distinguishes the tests}{Multiplication of the derivative remainder by \(r\) gives \(6/\sqrt r+O(\sqrt r)\), which diverges. For \(\wrat\) the corresponding product is \(O(r)\) and tends to zero.}
\vfill\back{three}{the comparison of three tests}

\clearpage
\CFwhere{E\enspace / \enspace Endpoints of the flow}
\section{From estimates to continuation}\label{detail}
\noindent These details complete the passage from \CFuse{thm}{Theorem A} in support coordinates to its assertion for fixed initial data. All estimates are for a fixed speed and a fixed initial surface.

\CFstep{1}{The test at a double curvature}
The test can vanish faster than quadratically. We estimate the differentiated correction in terms of \(w\) itself before using the distance to the diagonal.
Use $k=p/d>0$, $V=-F>0$ and $H$ from Appendix~\ref{umbilic}. Put $z=w^k/V$. The Hessian of the correction off the diagonal is
\[
 D^2(wH(z))=H(z)D^2w+H'(z)(Dw\otimes Dz+Dz\otimes Dw)
      +wH''(z)Dz\otimes Dz+wH'(z)D^2z .
\]
On a compact positive curvature neighborhood the four orders are $O(w^k)$, $O(w^k)$, $O(w^{2k})$ and $O(w^k)$. Only now do we use $w\le C|a-b|^2$. No lower bound on $w/|a-b|^2$ is required. At a diagonal point $y$, the zero extension of the gradient has size $O(|x-y|^{1+2k})$, so its derivative there is zero. This also explains why no singular derivative of $w^k$ is needed at an umbilic.

\CFstep{2}{A limit in the original time variable}
Apply the estimates of §\ref{anal} and Appendix~\ref{appa} on strips of fixed length ending before the putative final time.
Fix $0<2\delta<T$ and apply the interior bounds on $[t-2\delta,t]$ for $t$ near $T$. Since $s_t=\Phi(\rr[s])$ is bounded, $s$ has a unique uniform limit. The uniform bounds in $C^{j+1}$ and compactness in $C^j$ give convergence of the entire family in $C^j$ for every $j$. Otherwise a sequence staying away from the limit would have a convergent subsequence with the same uniform limit. The radius inequalities pass to the limit in $C^2$. Repeated time differentiation of the equation expresses each time derivative by smooth functions of spatial jets on this compact positive range.

\CFstep{3}{Recovering the prescribed parametrization}
A smooth limit in normal coordinates leaves one task. We must also continue the original labeling of the points.
Restart the uniformly parabolic equation at the limit by \cite[Theorem~1.1]{Huang}. The matching jets give one smooth support function across $T$. Set $Y=s\nu+\nb s$. Since $\dd Y=\rr[s]$ on tangent spaces, the time-dependent field
\[
 W(\nu,t)=-(\dd Y)^{-1}(\partial_tY)^\top
\]
is smooth across $T$. Its flow on the compact sphere, starting with the Gauss map of the given initial embedding, consists of diffeomorphisms $\varphi_t$. The chain rule cancels the tangential velocity in $Y(\varphi_t,t)$, leaving $-F\nu$. Uniqueness of the support equation and then of this ordinary differential equation identifies the extension with the given solution before $T$. This justifies the continuation argument in both signs of the speed. \hfill$\square$

\clearpage
\CFwhere{Glossary\enspace / \enspace Concepts and proof steps}

\begingroup\fontsize{11.55}{14.6}\selectfont\setlength{\parskip}{3.4pt}\CFglossary\label{glossary}
\newcommand{\term}[3]{\par\addvspace{5pt}\noindent{\sffamily\bfseries\color{Navy}\hyperref[#2]{#1\enspace{\sml p.\,\pageref*{#2}}}}\par\nobreak\vspace{-2pt}#3\par}
\term{Base and dual base}{dualdef}{For an outward speed \(V\) of degree \(-p\), \(f=V^{-1/p}\) has degree one. Inverse concavity means concavity of \(f_*(a,b)=1/f(1/a,1/b)\). Proposition~\ref{familyclaim} separates these hypotheses from the MPF condition.}
\term{Curvature pinching}{pin}{A bound \(b/a\le\Pi\) holds throughout the flow. It compares both curvatures with the scale determined by the speed. Convergence of the ratio to one is a stronger assertion.}
\term{Level slope}{mpf}{At \(0<a<b\), a level set of \(w\) has tangent direction \((1,\alpha)\) with \(\alpha=-w_a/w_b\). The earlier asymptotic condition also restricts its derivative, as in \eqref{oldbranch}.}
\term{Maximum-principle function (MPF)}{mpf}{A symmetric \(C^2\) test on the full positive quadrant, homogeneous of degree \(\chi\ne0\), satisfying (M1)--(M4). Its spatial maximum cannot increase. A sign check restricted to a smaller cone would not suffice here.}
\term{Modified test}{transform}{In expansion, replace \(1/U\) by \(1/U-\lambda\), where \(\lambda\) is its limit at large ratios. The corresponding \(\widehat w\) has its own initial maximum. It agrees with \(w\) when \(\lambda=0\).}
\term{Normal coordinates}{supportdef}{The inverse Gauss map labels a surface point by its outer unit normal. It puts every surface on the same parameter sphere, where the limits in Theorem~\ref{thm} are taken.}
\term{Reaction and gradient terms}{crit}{At a positive maximum, \(C_w\) is independent of curvature derivatives. The coefficients \(E_w,G_w\) multiply the two remaining squares. Controlling all three gives the maximum estimate.}
\term{Round convergence}{thm}{After translation and division by the spherical scale, the inverse Gauss maps converge in all derivatives to \(\nu\mapsto\nu\). In contraction the center must be the extinction point.}
\term{Scale-invariant quotient}{U}{The powers in \(U=w^{\sigma/\chi}/\abs F\) cancel under dilation. Growth at large ratios turns a bound on \(U\) into pinching. Figure~\ref{fig} illustrates the alternative when \(U\) stays bounded.}
\term{Support function}{supportdef}{The maximum of \(\ip y\nu\) over the body gives the signed position of the supporting plane. The eigenvalues of \(\nb^2s+s\gb\) are the principal radii.}
\term{Umbilic}{coeff}{A point with \(a=b\). Every MPF vanishes there. The first-contact proof evaluates its gradient coefficients only at points with unequal curvatures.}\par\endgroup

\clearpage
\CFwhere{Notation\enspace / \enspace Geometry, flow and test}

\CFnotation\label{index}
\newcommand{\ngrp}[1]{\multicolumn{3}{@{}l}{\sffamily\bfseries\color{Navy}#1}\\[1pt]}
\newcommand{\nr}[3]{\(#1\)& #2&\hyperref[#3]{p.\,\pageref*{#3}}\\}
\newcommand{\nheader}{\toprule
{\sffamily\bfseries Symbol}&{\sffamily\bfseries Meaning and scope}&{\sffamily\bfseries First definition}\\\midrule}
\newcommand{\nsep}{\addlinespace[4pt]\midrule\addlinespace[2pt]}
\begingroup\fontsize{10.55}{12.7}\selectfont\renewcommand{\arraystretch}{1.14}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}Xr@{}}
\nheader
\ngrp{Geometry}
\nr{\Omega_t,\ M_t,\ X,\ \nu}{Convex body, boundary, embedding, outer unit normal.}{intro}
\nr{a\le b,\ H,\ K}{Principal curvatures, their sum and product.}{intro}
\nr{\Sp,\ \gb,\ \nb,\ \Lb}{Unit sphere, its metric, connection and Laplacian.}{normal}
\nr{s,\ Y,\ \rr[s]}{Support, inverse Gauss map, radius tensor \(\nb^2s+s\gb\).}{support}
\nr{\ell_1,\ell_2}{Principal radii \(1/a\ge1/b\).}{widthpage}
\nr{g_{ij},\ h_{ij},\ \nabla}{Induced metric, second fundamental form, surface connection. A semicolon denotes its covariant derivative.}{evol}
\nr{\kappa_i,\ U_i}{Principal curvatures and matrices \((h_{k\ell;i})\) in a principal frame.}{evol}
\nsep
\ngrp{Flow and normalization}
\nr{F,\ \sigma,\ c}{Signed speed, its degree and \(\abs{F(1,1)}\). Subscripts \(a,b\) denote partial derivatives.}{flow}
\nr{t,\ T,\ R(t),\ R_*}{Physical time, maximal time, comparison scale, constant for exponential growth.}{thm}
\nr{x_*,\ o}{Extinction point and arbitrary fixed center for expansion.}{thm}
\nr{\Phi,\ \dot\Phi}{Operator \(-F(S^{-1})\) on radius tensors and its matrix derivative.}{scalar}
\nr{A,\ \LL}{Trace of \(\dot\Phi\) and parabolic operator on the normal sphere.}{speed}
\nr{L,\ \dot F,\ \ddot F}{Parabolic operator on \(M_t\) and spectral derivatives, Section 3.}{evol}
\nr{u,\ \tau}{Normalized support \(s/R\) and \(-\log R\) in contraction.}{endc}
\nr{v}{Normalized speed \(V/(cR^p)\) in expansion.}{v}
\nr{\tau}{Time \(+\log R\) in expansion.}{lowerproof}
\nsep
\ngrp{Test functions}
\nr{w,\ \chi,\ \alpha}{MPF, its degree and slope \(-w_a/w_b\).}{mpf}
\nr{D_\alpha^2,\ B_\times}{Hessian on the fixed tangent \((1,\alpha)\), mixed coefficient in (1.2).}{def:hessian}
\nr{C_w,\ E_w,\ G_w}{Reaction term and two gradient coefficients in (M4).}{coeff}
\nr{w_0,\ m_0}{Initial maximum of \(w\), initial minimum of \(\abs F\).}{bounds}
\nr{r,\ x,\ U}{Ratio \(a/b\), logarithm \(\log(b/a)\) and quotient \(w^{\sigma/\chi}/\abs F\).}{U}
\nr{\widehat w,\ \widehat U}{Hats indicate the change of expanding test.}{change}
\nr{q,\ \eta,\ Q}{\(bF_b/(\sigma F)\), \(-bw_b/(\chi w)\), \(\coth(x/2)\). A prime means \(\dd/\dd x\) for functions of \(x\).}{slopes}
\bottomrule
\end{tabularx}\par
\endgroup

\clearpage
\CFwhere{Notation\enspace / \enspace Local quantities}

\subhead{Local quantities by proof step}
\begingroup\fontsize{10.55}{12.7}\selectfont\renewcommand{\arraystretch}{1.14}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}Xr@{}}
\nheader
\ngrp{Common estimates and contraction}
\nr{A^{ij},\ z}{Averaged derivative and difference of supports in comparison.}{order}
\nr{r,\ r'}{Sphere radius and derivative in physical time in \eqref{ode}.}{ode}
\nr{y,\ z}{Independent components \(h_{11;1},h_{22;2}\) in Section 3.}{evol}
\nr{h,\ \gamma,\ \beta}{Generic support and coefficients in the regularity lemma.}{reg}
\nr{\Pi,\ B_\varepsilon}{Bound on \(b/a\), constant in improved contracting pinching.}{pin}
\nr{m,\ \rho,\ \xi,\ Z_\rho}{\(1+\sigma\), inner comparison scale, \(F/(s-\rho)\) and \(\rho^m\xi\).}{tsostate}
\nr{\bar s,\ z,\ \delta,\ \mathsf d}{Mean support, Steiner point, uniform spherical error and diameter.}{widthpage}
\nr{r_\pm}{Radii \(\bar s\pm\delta\) in the center comparison. In \eqref{reg} these letters denote fixed radius bounds.}{finishc}
\nsep
\ngrp{Expansion}
\nr{p,\ d,\ V,\ \lambda}{\(-\sigma,-\chi,-F\), and the limit of \(1/U\) at infinity.}{change}
\nr{\mu,\ D,\ \Ee,\ \Gg}{\(1-q,\ \eta+q\) and signed gradient expressions.}{log}
\nr{R_E,\ R_G,\ S_E}{Right sides of \eqref{E}, \eqref{G} and slack \(D'/D-R_E(D)\).}{log}
\nr{P,\ j,\ h,\ \theta}{\(1/U,\ D/(D+\mu),\ pj/Q,\ 1-\lambda/P\), all for \(x>0\).}{subtract}
\nr{f}{Degree-one base \(V^{-1/p}\).}{basefirst}
\nr{\widetilde f}{Normalization \(2c^{1/p}f\) in Section 7.}{context}
\nr{M,\ J_e,\ \osc s}{Initial maximum of \(s\), reflection in \(e^\perp\), \(\max s-\min s\).}{lifetime}
\nr{z}{Speed ratio \(V/s\) for \(p\le1\).}{global}
\nr{z,\ L}{\(V/(2L-s)\) for \(p>1\), \(L=\max s(\cdot,t_1)\).}{highp}
\nr{\delta}{Small positive barrier parameter in Section 6.5.}{lowerproof}
\nr{\mathcal D,\ \mathcal B,\ Z}{Normalized operator, \(A/(cR^{p-1})\), barrier quantity \(v+1-u\).}{lowerproof}
\nsep
\ngrp{Examples and local calculations}
\nr{f_*}{Dual base.}{dualdef}
\nr{f_\varepsilon,\ \varphi}{Perturbed harmonic base and even bump.}{bump}
\nr{y,\ N,\ q_0}{Slope of the degree-\(-1\) test, \(1+2y+2y^2\) in D.1, harmonic slope.}{verify}
\nr{\wrat,\ \etarat,\ \Ur}{Rational test, its slope \(\eta\) and quotient \(\wrat f_\varepsilon^2\).}{rational}
\nr{k,\ K_0}{\(b/a\) and \((\max_{M_0}\wrat)/m_0\) in the direct estimate.}{ratbound}
\nr{\zeta,\ \psi,\ F_\psi}{Cutoff, \(C^2\) perturbation and speed in Section 9.}{rough}
\nr{L}{Long semiaxis of the initial ellipsoid.}{ellipsoid}
\nr{S,\ u}{Curvature ratio on the meridian, local variable \(x/\varepsilon-1/2\) in \fx{crossing}.}{ellratio}
\nr{x,\ u,\ J,\ P_x}{Disk variable, homogeneous extension, its Hessian and projection in A.}{appa}
\nr{u,\ \zeta}{Meridian restriction of \(s\) and linear harmonic in B.1.}{appb}
\nr{\varrho,\ \widehat\alpha}{\(\sqrt r\) and modified level slope in D.3.}{asymptotic}
\bottomrule
\end{tabularx}\par
\endgroup

\clearpage\CFwhere{References\enspace / \enspace Literature}
\phantomsection\label{refs}\addcontentsline{toc}{section}{References}
\providecommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begingroup\fontsize{10.8}{13.35}\selectfont

\endgroup

\clearpage\CFwhere{Program sources}\CFnormal
\phantomsection\section*{Program sources}\label{sources:prog}\addcontentsline{toc}{section}{Program sources}
\noindent Paths refer to the source archive accompanying this edition. The runtime baseline is Python 3.12.16 with assertions enabled. Use a copy for scripts that write files. Unless specified, inputs are constants and formulas in the source, arithmetic in proof scripts is exact, and output is written to the terminal. Records are relative to \texttt{anc/} unless a figure is named. See \texttt{anc/README.yaml} for details.
\par\CFtag{Reading the roles.} Only entries marked \emph{Part of the proof} can supply a required finite calculation. Independent checks are supplementary. Illustrations and explorations use approximate values where appropriate. A driver runs other tests.
\par Run commands from the directory containing \texttt{main.tex}.
\begingroup\setlength{\parskip}{3pt}\raggedright
\CFprogram{1}{check\_identities.py}{Independent check}{Rational substitutions in the gradient, quotient and perturbation identities give 88 exact checks. The analytic proofs do not use this sample.}{\texttt{python3 anc/check\_identities.py}\par Record\enspace \texttt{check\_identities.log}\enspace $\cdot$\enspace\CFuse{appd}{See the calculation}}
\endgroup

\end{document}